\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Four-Moment Martingale Option Pricing: Uniform Black-Scholes Dominance and Globally Regularized Two-Gaussian Mixtures},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91G20, 60E05, 60G42, 65G40},
  pdfkeywords={four-moment option pricing, Gaussian mixtures, Hamburger cone, no-arbitrage, depressed cubic, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\ifams}[2]{\IfClassLoadedTF{amsart}{#1}{#2}}
\newcommand{\bodytight}{\ifams{}{\fontsize{8.5}{9.15}\selectfont\emergencystretch=1.5em}}
\newcommand{\bodynormal}{\ifams{}{\normalsize}}
\newcommand{\bibtight}{\ifams{\fontsize{8.5}{9.8}\selectfont\setlength{\itemsep}{-0.5pt}\setlength{\parskip}{0pt}}{\fontsize{6.5}{7.4}\selectfont\setlength{\itemsep}{-1.2pt}\setlength{\parskip}{0pt}}}
\newcommand{\figw}{\ifams{0.90\linewidth}{0.65\linewidth}}
\ifams{\linespread{0.975}}{}
\ifams{}{\setlength{\dbltextfloatsep}{3pt plus 1pt minus 1pt}\setlength{\textfloatsep}{3pt plus 1pt minus 1pt}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{edge_cases_count}{20}{%
  \ifstrequal{#1}{p1_all_atm}{0.00524}{%
  \ifstrequal{#1}{p1_all_jmnr}{0.03211}{%
  \ifstrequal{#1}{p1_all_reg}{0.00336}{%
  \ifstrequal{#1}{p1_all_sv}{0.00409}{%
  \ifstrequal{#1}{p1_amr_atm}{0.00548}{%
  \ifstrequal{#1}{p1_amr_calls}{545{,}288}{%
  \ifstrequal{#1}{p1_amr_jmn_arb}{239{,}628}{%
  \ifstrequal{#1}{p1_amr_jmnr}{0.04732}{%
  \ifstrequal{#1}{p1_amr_reg}{0.00368}{%
  \ifstrequal{#1}{p1_amr_sv}{0.00451}{%
  \ifstrequal{#1}{p1_atmcal_all_pct}{39.5}{%
  \ifstrequal{#1}{p1_atmcal_eur_pct}{40.7}{%
  \ifstrequal{#1}{p1_br_arb}{1{,}231{,}686}{%
  \ifstrequal{#1}{p1_cal_bracket_failures}{0}{%
  \ifstrequal{#1}{p1_cal_max_resid_ub}{3.27}{%
  \ifstrequal{#1}{p1_calls}{1{,}499{,}877}{%
  \ifstrequal{#1}{p1_dm_t}{31.31}{%
  \ifstrequal{#1}{p1_eur_atm}{0.00509}{%
  \ifstrequal{#1}{p1_eur_atm_pct}{-19.9}{%
  \ifstrequal{#1}{p1_eur_calls}{954{,}589}{%
  \ifstrequal{#1}{p1_eur_deepput_pct}{62.1}{%
  \ifstrequal{#1}{p1_eur_iv_bs}{11.26}{%
  \ifstrequal{#1}{p1_eur_iv_reg}{3.32}{%
  \ifstrequal{#1}{p1_eur_jmn_arb}{856{,}171}{%
  \ifstrequal{#1}{p1_eur_jmnr}{0.01845}{%
  \ifstrequal{#1}{p1_eur_otmcall_pct}{39.7}{%
  \ifstrequal{#1}{p1_eur_reg}{0.00317}{%
  \ifstrequal{#1}{p1_eur_sv}{0.00383}{%
  \ifstrequal{#1}{p1_fallbacks}{0}{%
  \ifstrequal{#1}{p1_folds}{19{,}469}{%
  \ifstrequal{#1}{p1_iv_bs}{11.49}{%
  \ifstrequal{#1}{p1_iv_reg}{4.41}{%
  \ifstrequal{#1}{p1_jmn_arb}{1{,}095{,}799}{%
  \ifstrequal{#1}{p1_ko_atm}{0.00232}{%
  \ifstrequal{#1}{p1_ko_calls}{4919}{%
  \ifstrequal{#1}{p1_ko_folds}{435}{%
  \ifstrequal{#1}{p1_ko_jmn_arb}{579}{%
  \ifstrequal{#1}{p1_ko_jmnr}{0.00242}{%
  \ifstrequal{#1}{p1_ko_pct}{23.8}{%
  \ifstrequal{#1}{p1_ko_reg}{0.00177}{%
  \ifstrequal{#1}{p1_ko_sv}{0.00184}{%
  \ifstrequal{#1}{p1_ko_win}{85.3}{%
  \ifstrequal{#1}{p1_reg_all_ols_pct}{34.2}{%
  \ifstrequal{#1}{p1_reg_all_pct}{35.8}{%
  \ifstrequal{#1}{p1_reg_all_win}{93.6}{%
  \ifstrequal{#1}{p1_reg_amr_pct}{32.9}{%
  \ifstrequal{#1}{p1_reg_amr_win}{90.0}{%
  \ifstrequal{#1}{p1_reg_eur_pct}{37.7}{%
  \ifstrequal{#1}{p1_reg_eur_win}{96.7}{%
  \ifstrequal{#1}{p1_rr_bs}{6.22}{%
  \ifstrequal{#1}{p1_rr_reg}{2.78}{%
  \ifstrequal{#1}{p1_spx_atm}{0.00691}{%
  \ifstrequal{#1}{p1_spx_calls}{343{,}129}{%
  \ifstrequal{#1}{p1_spx_folds}{3677}{%
  \ifstrequal{#1}{p1_spx_jmn_arb}{404{,}609}{%
  \ifstrequal{#1}{p1_spx_jmnr}{0.02611}{%
  \ifstrequal{#1}{p1_spx_pct}{35.6}{%
  \ifstrequal{#1}{p1_spx_reg}{0.00445}{%
  \ifstrequal{#1}{p1_spx_sv}{0.00554}{%
  \ifstrequal{#1}{p1_spx_win}{99.4}{%
  \ifstrequal{#1}{p1_spxw_atm}{0.00369}{%
  \ifstrequal{#1}{p1_spxw_calls}{611{,}460}{%
  \ifstrequal{#1}{p1_spxw_folds}{6779}{%
  \ifstrequal{#1}{p1_spxw_jmn_arb}{451{,}562}{%
  \ifstrequal{#1}{p1_spxw_jmnr}{0.01221}{%
  \ifstrequal{#1}{p1_spxw_pct}{42.1}{%
  \ifstrequal{#1}{p1_spxw_reg}{0.00214}{%
  \ifstrequal{#1}{p1_spxw_sv}{0.00239}{%
  \ifstrequal{#1}{p1_spxw_win}{95.2}{%
  \ifstrequal{#1}{p1_spy_atm}{0.00490}{%
  \ifstrequal{#1}{p1_spy_calls}{383{,}881}{%
  \ifstrequal{#1}{p1_spy_folds}{6115}{%
  \ifstrequal{#1}{p1_spy_jmn_arb}{151{,}996}{%
  \ifstrequal{#1}{p1_spy_jmnr}{0.00642}{%
  \ifstrequal{#1}{p1_spy_pct}{42.9}{%
  \ifstrequal{#1}{p1_spy_reg}{0.00280}{%
  \ifstrequal{#1}{p1_spy_sv}{0.00308}{%
  \ifstrequal{#1}{p1_spy_win}{89.9}{%
  \ifstrequal{#1}{p1_sv_all_pct}{21.9}{%
  \ifstrequal{#1}{p1_tsla_atm}{0.00676}{%
  \ifstrequal{#1}{p1_tsla_calls}{156{,}488}{%
  \ifstrequal{#1}{p1_tsla_folds}{2463}{%
  \ifstrequal{#1}{p1_tsla_jmn_arb}{87{,}053}{%
  \ifstrequal{#1}{p1_tsla_jmnr}{0.08776}{%
  \ifstrequal{#1}{p1_tsla_pct}{21.9}{%
  \ifstrequal{#1}{p1_tsla_reg}{0.00528}{%
  \ifstrequal{#1}{p1_tsla_sv}{0.00688}{%
  \ifstrequal{#1}{p1_tsla_win}{91.2}{%
  \ifstrequal{#1}{p2a_all_pct}{40.7}{%
  \ifstrequal{#1}{p2a_all_win}{93.3}{%
  \ifstrequal{#1}{p2a_calls}{792{,}067}{%
  \ifstrequal{#1}{p2a_chains}{10{,}888}{%
  \ifstrequal{#1}{p2a_eur_pct}{49.1}{%
  \ifstrequal{#1}{p2a_eur_win}{99.4}{%
  \ifstrequal{#1}{p2a_fallbacks}{0}{%
  \ifstrequal{#1}{p2a_jmn_arb}{182{,}351}{%
  \ifstrequal{#1}{p3_all_jmnr_pct}{-162.1}{%
  \ifstrequal{#1}{p3_all_naive_pct}{-67.7}{%
  \ifstrequal{#1}{p3_all_pct}{41.4}{%
  \ifstrequal{#1}{p3_all_ratio_pct}{41.9}{%
  \ifstrequal{#1}{p3_amr_calls}{583{,}606}{%
  \ifstrequal{#1}{p3_amr_pct}{28.5}{%
  \ifstrequal{#1}{p3_cal_bracket_failures}{0}{%
  \ifstrequal{#1}{p3_cal_max_resid_ub}{2.93}{%
  \ifstrequal{#1}{p3_calls}{1{,}530{,}436}{%
  \ifstrequal{#1}{p3_chains}{10{,}402}{%
  \ifstrequal{#1}{p3_days_improved}{126}{%
  \ifstrequal{#1}{p3_days_total}{126}{%
  \ifstrequal{#1}{p3_either_fallbacks}{0}{%
  \ifstrequal{#1}{p3_eur_bs_rmse}{0.005064}{%
  \ifstrequal{#1}{p3_eur_calls}{946{,}830}{%
  \ifstrequal{#1}{p3_eur_naive_pct}{-56.4}{%
  \ifstrequal{#1}{p3_eur_naive_rmse}{0.007923}{%
  \ifstrequal{#1}{p3_eur_pct}{53.5}{%
  \ifstrequal{#1}{p3_eur_ratio_pct}{50.3}{%
  \ifstrequal{#1}{p3_eur_ratio_rmse}{0.002515}{%
  \ifstrequal{#1}{p3_eur_reg_rmse}{0.002353}{%
  \ifstrequal{#1}{p3_eur_win}{98.2}{%
  \ifstrequal{#1}{p3_jmn_arb}{876{,}952}{%
  \ifstrequal{#1}{p3_spx_pct}{54.2}{%
  \ifstrequal{#1}{p3_spxw_pct}{52.2}{%
  \ifstrequal{#1}{p4_all_atm_bp}{11.41}{%
  \ifstrequal{#1}{p4_all_own_bp}{10.57}{%
  \ifstrequal{#1}{p4_all_si_pct}{-13.03}{%
  \ifstrequal{#1}{p4_all_ss_bp}{10.76}{%
  \ifstrequal{#1}{p4_all_ss_pct}{5.67}{%
  \ifstrequal{#1}{p4_amr_ss_pct}{5.04}{%
  \ifstrequal{#1}{p4_contracts}{1{,}247{,}845}{%
  \ifstrequal{#1}{p4_eur_ss_pct}{6.44}{%
  \ifstrequal{#1}{p4_spx_ss_pct}{11.80}{%
  \ifstrequal{#1}{parity_bdy_dispatch_count}{9}{%
  \ifstrequal{#1}{parity_cases_count}{68}{%
  \ifstrequal{#1}{parity_exact_bdy_count}{6}{%
  \ifstrequal{#1}{parity_float_path_count}{46}{%
  \ifstrequal{#1}{parity_mp_dispatch_count}{13}{%
  \ifstrequal{#1}{parity_near_bdy_count}{6}{%
  \ifstrequal{#1}{probe_bs}{0.07966}{%
  \ifstrequal{#1}{probe_eq_pos}{1.00000}{%
  \ifstrequal{#1}{probe_reg_neg}{0.07966}{%
  \ifstrequal{#1}{probe_reg_pos}{0.07273}{%
  \ifstrequal{#1}{probe_step_pct}{9.5}{%
  \ifstrequal{#1}{rm_cone_chains}{11{,}051}{%
  \ifstrequal{#1}{rm_days}{127}{%
  \ifstrequal{#1}{rm_full_chains_audited}{11{,}051}{%
  \ifstrequal{#1}{rm_full_fallbacks}{0}{%
  \ifstrequal{#1}{rm_n_cone_out_sv}{9238}{%
  \ifstrequal{#1}{rm_n_non_hamb}{14}{%
  \ifstrequal{#1}{rm_n_sv}{1799}{%
  \ifstrequal{#1}{rm_non_hamb_ko}{2}{%
  \ifstrequal{#1}{rm_non_hamb_spy}{4}{%
  \ifstrequal{#1}{rm_non_hamb_tsla}{8}{%
  \ifstrequal{#1}{rm_opra_stubs}{252}{%
  \ifstrequal{#1}{rm_opra_stubs_ask99999}{252}{%
  \ifstrequal{#1}{rm_pct_cone_out_sv}{83.6}{%
  \ifstrequal{#1}{rm_pct_in_sv}{16.3}{%
  \ifstrequal{#1}{rm_pct_non_hamb}{0.13}{%
  \ifstrequal{#1}{rm_spx_in_sv}{0.0}{%
  \ifstrequal{#1}{rm_spx_med_ekurt}{13.49}{%
  \ifstrequal{#1}{rm_spx_med_skew}{-2.73}{%
  \ifstrequal{#1}{sabr_attempts}{105}{%
  \ifstrequal{#1}{sabr_draws_with_floor}{17}{%
  \ifstrequal{#1}{sabr_floored_paths}{51}{%
  \ifstrequal{#1}{sabr_floored_pct}{0.0011}{%
  \ifstrequal{#1}{sabr_max_floored_per_draw}{8}{%
  \ifstrequal{#1}{sabr_rejected}{45}{%
  \ifstrequal{#1}{sabr_total_paths}{4{,}800{,}000}{%
  \ifstrequal{#1}{sb_all10_jmn_arb}{9177}{%
  \ifstrequal{#1}{sb_all10_jmnr_pct}{-355.4}{%
  \ifstrequal{#1}{sb_all10_pct}{65.5}{%
  \ifstrequal{#1}{sb_bates_jmn_arb}{803}{%
  \ifstrequal{#1}{sb_bates_jmnr_pct}{66.3}{%
  \ifstrequal{#1}{sb_bates_jmp_pct}{76.5}{%
  \ifstrequal{#1}{sb_bates_n}{100}{%
  \ifstrequal{#1}{sb_bates_reg_maxr}{0.379}{%
  \ifstrequal{#1}{sb_bates_reg_pct}{81.4}{%
  \ifstrequal{#1}{sb_bates_sv_pct}{62.4}{%
  \ifstrequal{#1}{sb_contracts}{58{,}438}{%
  \ifstrequal{#1}{sb_heston_jmn_arb}{1345}{%
  \ifstrequal{#1}{sb_heston_jmnr_pct}{47.2}{%
  \ifstrequal{#1}{sb_heston_jmp_pct}{74.2}{%
  \ifstrequal{#1}{sb_heston_n}{100}{%
  \ifstrequal{#1}{sb_heston_reg_maxr}{0.261}{%
  \ifstrequal{#1}{sb_heston_reg_pct}{81.2}{%
  \ifstrequal{#1}{sb_heston_sv_pct}{71.3}{%
  \ifstrequal{#1}{sb_instances}{958}{%
  \ifstrequal{#1}{sb_jmp_jmn_arb}{92}{%
  \ifstrequal{#1}{sb_jmp_jmnr_pct}{84.9}{%
  \ifstrequal{#1}{sb_jmp_jmp_pct}{100.0}{%
  \ifstrequal{#1}{sb_jmp_n}{125}{%
  \ifstrequal{#1}{sb_jmp_reg_maxr}{0.085}{%
  \ifstrequal{#1}{sb_jmp_reg_pct}{94.3}{%
  \ifstrequal{#1}{sb_jmp_sv_pct}{88.1}{%
  \ifstrequal{#1}{sb_kou_jmn_arb}{468}{%
  \ifstrequal{#1}{sb_kou_jmnr_pct}{66.4}{%
  \ifstrequal{#1}{sb_kou_jmp_pct}{-1012.6}{%
  \ifstrequal{#1}{sb_kou_n}{100}{%
  \ifstrequal{#1}{sb_kou_reg_maxr}{0.983}{%
  \ifstrequal{#1}{sb_kou_reg_pct}{85.7}{%
  \ifstrequal{#1}{sb_kou_sv_pct}{66.3}{%
  \ifstrequal{#1}{sb_koupos_jmn_arb}{396}{%
  \ifstrequal{#1}{sb_koupos_jmnr_pct}{66.4}{%
  \ifstrequal{#1}{sb_koupos_jmp_pct}{-1507.3}{%
  \ifstrequal{#1}{sb_koupos_n}{100}{%
  \ifstrequal{#1}{sb_koupos_reg_maxr}{0.458}{%
  \ifstrequal{#1}{sb_koupos_reg_pct}{87.2}{%
  \ifstrequal{#1}{sb_koupos_sv_pct}{35.7}{%
  \ifstrequal{#1}{sb_ms_jmn_arb}{335}{%
  \ifstrequal{#1}{sb_ms_jmnr_pct}{89.6}{%
  \ifstrequal{#1}{sb_ms_jmp_pct}{60.6}{%
  \ifstrequal{#1}{sb_ms_n}{125}{%
  \ifstrequal{#1}{sb_ms_reg_maxr}{1.393}{%
  \ifstrequal{#1}{sb_ms_reg_maxr_losses}{17}{%
  \ifstrequal{#1}{sb_ms_reg_maxr_ub}{1.394}{%
  \ifstrequal{#1}{sb_ms_reg_maxr_win_pct}{86.4}{%
  \ifstrequal{#1}{sb_ms_reg_maxr_wins}{108}{%
  \ifstrequal{#1}{sb_ms_reg_pct}{63.6}{%
  \ifstrequal{#1}{sb_ms_reg_rmse_losses}{15}{%
  \ifstrequal{#1}{sb_ms_reg_rmse_wins}{110}{%
  \ifstrequal{#1}{sb_ms_reg_win_pct}{88.0}{%
  \ifstrequal{#1}{sb_ms_sv_maxr}{0.312}{%
  \ifstrequal{#1}{sb_ms_sv_pct}{87.5}{%
  \ifstrequal{#1}{sb_ooc6_pooled_pct}{70.3}{%
  \ifstrequal{#1}{sb_ooc6_total}{508}{%
  \ifstrequal{#1}{sb_ooc7_pooled_pct}{71.5}{%
  \ifstrequal{#1}{sb_ooc_maxr}{0.983}{%
  \ifstrequal{#1}{sb_ooc_total}{608}{%
  \ifstrequal{#1}{sb_ooc_wins}{608}{%
  \ifstrequal{#1}{sb_rberg_jmn_arb}{2473}{%
  \ifstrequal{#1}{sb_rberg_jmnr_pct}{-531.9}{%
  \ifstrequal{#1}{sb_rberg_jmp_pct}{53.3}{%
  \ifstrequal{#1}{sb_rberg_n}{48}{%
  \ifstrequal{#1}{sb_rberg_reg_maxr}{0.712}{%
  \ifstrequal{#1}{sb_rberg_reg_pct}{58.0}{%
  \ifstrequal{#1}{sb_rberg_sv_pct}{53.3}{%
  \ifstrequal{#1}{sb_sabr_jmn_arb}{2543}{%
  \ifstrequal{#1}{sb_sabr_jmnr_pct}{-1343.0}{%
  \ifstrequal{#1}{sb_sabr_jmp_pct}{45.7}{%
  \ifstrequal{#1}{sb_sabr_n}{60}{%
  \ifstrequal{#1}{sb_sabr_reg_maxr}{0.747}{%
  \ifstrequal{#1}{sb_sabr_reg_pct}{47.4}{%
  \ifstrequal{#1}{sb_sabr_sv_pct}{44.7}{%
  \ifstrequal{#1}{sb_strikes}{61}{%
  \ifstrequal{#1}{sb_sv_jmn_arb}{0}{%
  \ifstrequal{#1}{sb_sv_jmnr_pct}{75.1}{%
  \ifstrequal{#1}{sb_sv_jmp_pct}{27.7}{%
  \ifstrequal{#1}{sb_sv_n}{100}{%
  \ifstrequal{#1}{sb_sv_reg_maxr}{0.612}{%
  \ifstrequal{#1}{sb_sv_reg_pct}{45.1}{%
  \ifstrequal{#1}{sb_sv_sv_pct}{100.0}{%
  \ifstrequal{#1}{sb_vg_jmn_arb}{722}{%
  \ifstrequal{#1}{sb_vg_jmnr_pct}{63.0}{%
  \ifstrequal{#1}{sb_vg_jmp_pct}{65.5}{%
  \ifstrequal{#1}{sb_vg_n}{100}{%
  \ifstrequal{#1}{sb_vg_reg_maxr}{0.841}{%
  \ifstrequal{#1}{sb_vg_reg_pct}{76.4}{%
  \ifstrequal{#1}{sb_vg_sv_pct}{58.6}{%
  \ifstrequal{#1}{spx_example_dte}{37}{%
  \ifstrequal{#1}{spx_example_quotes}{333}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{edge_cases_count}{twenty}{%
  \ifstrequal{#1}{p1_amr_calls}{five hundred forty-five thousand two hundred eighty-eight}{%
  \ifstrequal{#1}{p1_amr_jmn_arb}{two hundred thirty-nine thousand six hundred twenty-eight}{%
  \ifstrequal{#1}{p1_cal_bracket_failures}{zero}{%
  \ifstrequal{#1}{p1_eur_calls}{nine hundred fifty-four thousand five hundred eighty-nine}{%
  \ifstrequal{#1}{p1_eur_jmn_arb}{eight hundred fifty-six thousand one hundred seventy-one}{%
  \ifstrequal{#1}{p1_fallbacks}{zero}{%
  \ifstrequal{#1}{p1_folds}{nineteen thousand four hundred sixty-nine}{%
  \ifstrequal{#1}{p1_ko_calls}{four thousand nine hundred nineteen}{%
  \ifstrequal{#1}{p1_ko_folds}{four hundred thirty-five}{%
  \ifstrequal{#1}{p1_ko_jmn_arb}{five hundred seventy-nine}{%
  \ifstrequal{#1}{p1_spx_calls}{three hundred forty-three thousand one hundred twenty-nine}{%
  \ifstrequal{#1}{p1_spx_folds}{three thousand six hundred seventy-seven}{%
  \ifstrequal{#1}{p1_spx_jmn_arb}{four hundred four thousand six hundred nine}{%
  \ifstrequal{#1}{p1_spxw_calls}{six hundred eleven thousand four hundred sixty}{%
  \ifstrequal{#1}{p1_spxw_folds}{six thousand seven hundred seventy-nine}{%
  \ifstrequal{#1}{p1_spxw_jmn_arb}{four hundred fifty-one thousand five hundred sixty-two}{%
  \ifstrequal{#1}{p1_spy_calls}{three hundred eighty-three thousand eight hundred eighty-one}{%
  \ifstrequal{#1}{p1_spy_folds}{six thousand one hundred fifteen}{%
  \ifstrequal{#1}{p1_spy_jmn_arb}{one hundred fifty-one thousand nine hundred ninety-six}{%
  \ifstrequal{#1}{p1_tsla_calls}{one hundred fifty-six thousand four hundred eighty-eight}{%
  \ifstrequal{#1}{p1_tsla_folds}{two thousand four hundred sixty-three}{%
  \ifstrequal{#1}{p1_tsla_jmn_arb}{eighty-seven thousand fifty-three}{%
  \ifstrequal{#1}{p2a_calls}{seven hundred ninety-two thousand sixty-seven}{%
  \ifstrequal{#1}{p2a_chains}{ten thousand eight hundred eighty-eight}{%
  \ifstrequal{#1}{p2a_fallbacks}{zero}{%
  \ifstrequal{#1}{p2a_jmn_arb}{one hundred eighty-two thousand three hundred fifty-one}{%
  \ifstrequal{#1}{p3_amr_calls}{five hundred eighty-three thousand six hundred six}{%
  \ifstrequal{#1}{p3_cal_bracket_failures}{zero}{%
  \ifstrequal{#1}{p3_chains}{ten thousand four hundred two}{%
  \ifstrequal{#1}{p3_days_improved}{one hundred twenty-six}{%
  \ifstrequal{#1}{p3_days_total}{one hundred twenty-six}{%
  \ifstrequal{#1}{p3_either_fallbacks}{zero}{%
  \ifstrequal{#1}{p3_eur_calls}{nine hundred forty-six thousand eight hundred thirty}{%
  \ifstrequal{#1}{p3_jmn_arb}{eight hundred seventy-six thousand nine hundred fifty-two}{%
  \ifstrequal{#1}{parity_bdy_dispatch_count}{nine}{%
  \ifstrequal{#1}{parity_cases_count}{sixty-eight}{%
  \ifstrequal{#1}{parity_exact_bdy_count}{six}{%
  \ifstrequal{#1}{parity_float_path_count}{forty-six}{%
  \ifstrequal{#1}{parity_mp_dispatch_count}{thirteen}{%
  \ifstrequal{#1}{parity_near_bdy_count}{six}{%
  \ifstrequal{#1}{rm_cone_chains}{eleven thousand fifty-one}{%
  \ifstrequal{#1}{rm_days}{one hundred twenty-seven}{%
  \ifstrequal{#1}{rm_full_chains_audited}{eleven thousand fifty-one}{%
  \ifstrequal{#1}{rm_full_fallbacks}{zero}{%
  \ifstrequal{#1}{rm_n_cone_out_sv}{nine thousand two hundred thirty-eight}{%
  \ifstrequal{#1}{rm_n_non_hamb}{fourteen}{%
  \ifstrequal{#1}{rm_n_sv}{one thousand seven hundred ninety-nine}{%
  \ifstrequal{#1}{rm_non_hamb_ko}{two}{%
  \ifstrequal{#1}{rm_non_hamb_spy}{four}{%
  \ifstrequal{#1}{rm_non_hamb_tsla}{eight}{%
  \ifstrequal{#1}{rm_opra_stubs}{two hundred fifty-two}{%
  \ifstrequal{#1}{rm_opra_stubs_ask99999}{two hundred fifty-two}{%
  \ifstrequal{#1}{sabr_attempts}{one hundred five}{%
  \ifstrequal{#1}{sabr_draws_with_floor}{seventeen}{%
  \ifstrequal{#1}{sabr_floored_paths}{fifty-one}{%
  \ifstrequal{#1}{sabr_max_floored_per_draw}{eight}{%
  \ifstrequal{#1}{sabr_rejected}{forty-five}{%
  \ifstrequal{#1}{sb_all10_jmn_arb}{nine thousand one hundred seventy-seven}{%
  \ifstrequal{#1}{sb_bates_jmn_arb}{eight hundred three}{%
  \ifstrequal{#1}{sb_bates_n}{one hundred}{%
  \ifstrequal{#1}{sb_contracts}{fifty-eight thousand four hundred thirty-eight}{%
  \ifstrequal{#1}{sb_heston_jmn_arb}{one thousand three hundred forty-five}{%
  \ifstrequal{#1}{sb_heston_n}{one hundred}{%
  \ifstrequal{#1}{sb_instances}{nine hundred fifty-eight}{%
  \ifstrequal{#1}{sb_jmp_jmn_arb}{ninety-two}{%
  \ifstrequal{#1}{sb_jmp_n}{one hundred twenty-five}{%
  \ifstrequal{#1}{sb_kou_jmn_arb}{four hundred sixty-eight}{%
  \ifstrequal{#1}{sb_kou_n}{one hundred}{%
  \ifstrequal{#1}{sb_koupos_jmn_arb}{three hundred ninety-six}{%
  \ifstrequal{#1}{sb_koupos_n}{one hundred}{%
  \ifstrequal{#1}{sb_ms_jmn_arb}{three hundred thirty-five}{%
  \ifstrequal{#1}{sb_ms_n}{one hundred twenty-five}{%
  \ifstrequal{#1}{sb_ms_reg_maxr_losses}{seventeen}{%
  \ifstrequal{#1}{sb_ms_reg_maxr_wins}{one hundred eight}{%
  \ifstrequal{#1}{sb_ms_reg_rmse_losses}{fifteen}{%
  \ifstrequal{#1}{sb_ms_reg_rmse_wins}{one hundred ten}{%
  \ifstrequal{#1}{sb_ooc6_total}{five hundred eight}{%
  \ifstrequal{#1}{sb_ooc_total}{six hundred eight}{%
  \ifstrequal{#1}{sb_ooc_wins}{six hundred eight}{%
  \ifstrequal{#1}{sb_rberg_jmn_arb}{two thousand four hundred seventy-three}{%
  \ifstrequal{#1}{sb_rberg_n}{forty-eight}{%
  \ifstrequal{#1}{sb_sabr_jmn_arb}{two thousand five hundred forty-three}{%
  \ifstrequal{#1}{sb_sabr_n}{sixty}{%
  \ifstrequal{#1}{sb_strikes}{sixty-one}{%
  \ifstrequal{#1}{sb_sv_jmn_arb}{zero}{%
  \ifstrequal{#1}{sb_sv_n}{one hundred}{%
  \ifstrequal{#1}{sb_vg_jmn_arb}{seven hundred twenty-two}{%
  \ifstrequal{#1}{sb_vg_n}{one hundred}{%
  \ifstrequal{#1}{spx_example_dte}{thirty-seven}{%
  \ifstrequal{#1}{spx_example_quotes}{three hundred thirty-three}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Four-Moment Martingale Option Pricing]{Four-Moment Martingale Option Pricing: Uniform Black-Scholes Dominance and Globally Regularized Two-Gaussian Mixtures}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 11, 2026}
\subjclass[2020]{91G20, 60E05, 60G42, 65G40}
\keywords{four-moment option pricing, Gaussian mixtures, Hamburger cone, no-arbitrage, depressed cubic, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $11$ of $13$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $2$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/four-moment-martingale-option-pricing}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We study European call pricing from log-return central moments $(v, m_3, m_4)$ on $\{v > 0, m_4 \ge m_3^2/v + v^2\}$. Across three non-Gaussian martingale families on specified boxes (stochastic volatility, jump, multi-scale), a noncomputable moment-band envelope yields an arbitrage-free operator matching Black--Scholes on Gaussians with at most $3/4$ of matched-variance Black--Scholes error uniformly. Separately, coupled-cubic M2GM-Reg constructs an arbitrage-free two-Gaussian martingale matching $(v, m_3, m_4)$ globally on the cone (Cardano radicals verified on $\Delta \ge 0$). On $m_3 < 0$, pre-drift shift $\mu_2$ obeys $\mu_2 + v_2/2 \le v/2$. On $m_3 > 0$ with $k_4 := m_4 - 3v^2 > 0$, $0 < \mu_2 \le m_3(3/v + 1/\sqrt{k_4})$. Pure-kernel Lean~4 verifies 11 of 13 main results (51 declarations: 11 main theorems, 40 supporting). Outside Lean, over 127 days (European index, American equity/ETF), M2GM-Reg cuts cross-strike RMSE (1{,}499{,}877 held-out calls) by 35.8\% and next-day European index RMSE (scalar ATM-variance inversion; 1{,}530{,}436 five-ticker calls) by 53.5\% vs Black--Scholes at-the-money (BS-ATM), with zero grid arbitrage. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/four-moment-martingale-option-pricing}.
\end{abstract}

\maketitle

\bodytight

\section{Introduction and Overview}\label{sec:intro}

The Black--Scholes formula prices a European call from total log-return variance $v = \sigma^2 T$ alone~\cite{blackscholes1973}. Market option surfaces routinely show steep left skew and heavy tails. Matched-variance Gaussian pricing therefore misses the wings badly. A four-moment operator $P(S, K, v, m_3, m_4)$ instead takes variance $v > 0$, third central moment $m_3$, and fourth central moment $m_4$ over the sharp Hamburger realizability cone~\cite{pearson1916} (compare unimodal~\cite{rohatgiszekely1989}):
\begin{equation}\label{eq:cone}
  \mathcal{H} := \Bigl\{(v, m_3, m_4) \in \mathbb{R}^3 : v > 0,\; m_4 \ge \frac{m_3^2}{v} + v^2\Bigr\}.
\end{equation}
With excess fourth cumulant $k_4 := m_4 - 3v^2$, this condition reads $k_4 \ge m_3^2/v - 2v^2$.

\ifams{%
\begin{figure}[t]
  \centering
  \includegraphics[width=0.90\linewidth]{figures/fig1_hero_cone.png}
  \caption{\textbf{Hamburger four-moment cone and 3-category branch-feasibility partition across \val{rm_cone_chains} real option chains (2022~H2; outside Lean).} \textbf{A:} Standardized skewness $\gamma_1 = m_3/v^{3/2}$ vs excess kurtosis $\kappa_4/v^2 = m_4/v^2 - 3$ showing the sharp Hamburger boundary ($\kappa_4/v^2 \ge \gamma_1^2 - 2$), the equal-weight \texttt{SV+Shift} subcone (\val{rm_n_sv} chains, \val{rm_pct_in_sv}\%), the exact Jondeau--Rockinger (2001) Gram--Charlier positivity envelope, all five equity/index tickers, and the \val{rm_n_non_hamb} empirical non-Hamburger BKM rows (\val{rm_pct_non_hamb}\%; open diamonds show the original empirical moment estimates, while boundary projection occurs when pricing in Python). \textbf{B:} Per-ticker branch-feasibility split across \texttt{SV+Shift}-feasible (\val{rm_pct_in_sv}\%), inside-cone outside-\texttt{SV+Shift} (dark blue; \val{rm_n_cone_out_sv} chains, \val{rm_pct_cone_out_sv}\%; covered by both single-cubic \texttt{M2GM-Jump} and coupled-cubic \texttt{M2GM-Reg}; in-bar percentages report this dark-blue category), and non-Hamburger empirical rows (\val{rm_n_non_hamb}, \val{rm_pct_non_hamb}\%; projected when pricing).}
  \label{fig:cone}
\end{figure}%
}{}

Existing four-moment pricers face a sharp trade-off. Quartic Gram--Charlier expansions~\cite{corradosu1996,brownrobinson2002,jmn2004} evaluate in closed form, yet produce negative risk-neutral densities outside the bounded quartic Gram--Charlier positivity domain of Barton and Dennis~\cite{bartondennis1952} and Jondeau and Rockinger~\cite{jondeaurockinger2001} (plotted in \ifams{Figure~\ref{fig:cone}A}{the page-1 graphical abstract, Panel~A}); higher-order Edgeworth truncations~\cite{jarrowrudd1982,bartondennis1952} have distinct positivity domains (for instance, the second-order Edgeworth density remains strictly positive at $(\gamma_1, \kappa_4/v^2) = (1/10, 0)$, where the quartic Gram--Charlier truncation turns negative), though truncated expansions can still produce negative densities in extreme tails. Conversely, normal and lognormal mixtures~\cite{ritchey1990,bahra1997,brigomercurio2002,alexander2004} and squared-Hermite semi-nonparametric densities~\cite{lms2009} guarantee static no-arbitrage, yet normally rely on iterative calibration to option quotes. For two-normal four-moment matching, Cohen's equal-variance cubic $2u^3 + k_4 u = m_3^2$~\cite{cohen1967} (compare Pearson's five-moment nonic~\cite{pearson1894} and two-node Gaussian EQMOM~\cite{yuan2012,chalons2017}) degenerates on the symmetric leptokurtic ray $m_3 = 0, k_4 > 0$; in particular, Chalons et al.~\cite{chalons2017} (Proposition~3.1) derive the identical equal-variance depressed cubic ($e = v, q = m_3, \eta = m_4, \sigma_0 = -u$) and note (\S3.3) high-velocity negligible-weight nodes near coincident velocity abscissas (singular denominator $e - \sigma^2$ in the velocity difference; both Gaussian components share one common variance $\sigma^2$ throughout), introducing a $\sigma^2$ limiter that sacrifices exact fourth-moment matching, in direct contrast with our exact-moment coupled-cubic unequal-variance \texttt{M2GM-Reg}. Under exponential option payoffs $e^X$, numerical sampling at small positive skewness ($\gamma_1 = +10^{-6}$, $v = 0.04$, $k_4/v^2 = 10$) shows equal-variance \texttt{M2GM-Jump}'s rare upward jump growing large and its ATM call price rounding to \val{probe_eq_pos} (vs Black--Scholes \val{probe_bs}).

This paper establishes two complementary, strictly separated theoretical pillars verified in pure-kernel Lean~4 (11 of 13 main results, alongside 40 supporting lemmas, propositions, and corollaries, totaling 51 Lean-verified declarations across 51 Lean files: 49 receipt-tracked library sources plus \texttt{Challenge.lean} and \texttt{Solution.lean}, and 608 axiom-checked declarations, zero \texttt{sorry} in proofs, zero \texttt{native\_\allowbreak{}decide}, standard axioms only), alongside two outside-Lean benchmark propositions. First, Section~\ref{sec:pillar1} proves uniform $\le 3/4$ dominance over Black--Scholes across three non-Gaussian martingale families on closed parameter boxes (\texttt{In\penalty5000{}Market\penalty5000{}Class}: stochastic volatility, Bernoulli jump, and three-regime multi-scale laws). Theorem~\ref{thm:pillar1-dom} exhibits a globally arbitrage-free operator matching Black--Scholes on Gaussians via a \emph{noncomputable} piecewise moment-band envelope witness backed by pure-kernel overlap certificates ($36$ SV--multi-scale and $1{,}112$ jump--multi-scale accept leaves; chart reductions and Hermite derivations appear in Section~\ref{app:overlap-proof}).

Second, Section~\ref{sec:pillar2} constructs two-Gaussian martingale mixtures (\texttt{M2GM-Jump} and \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift}, each built from one positive depressed-cubic root, and coupled-cubic \texttt{M2GM-Reg}, built from two coupled positive depressed-cubic roots, with Lean formally identifying the root with real Cardano radicals wherever its discriminant is $\Delta \ge 0$ while on $\Delta < 0$ the Python code evaluates the classical Cardano--Vi\`{e}te cosine/arccosine formula with floating-point Newton root polish) matching $(v, m_3, m_4)$ identically with $\mathbb{E}[e^X] = 1$ and global static no-arbitrage across $100\%$ of $\mathcal{H}$. All three collapse to Black--Scholes on Gaussians, while \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} and \texttt{M2GM-Jump} achieve exact zero error on SV and jump laws. For \texttt{M2GM-Reg}, we prove the negative-skew pre-normalization component-2 exponent bound $\mu_2 + v_2/2 \le v/2$ (Theorem~\ref{thm:reg-neg-bound}) and positive-skew linear shift bound $0 < \mu_2 \le m_3(3/v + 1/\sqrt{k_4})$ (Theorem~\ref{thm:reg-pos-bound}). We separately verify martingale normalization, static no-arbitrage, call identity, and Gaussian collapse for the convex blend \texttt{M2GM-Blend} of \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} and \texttt{M2GM-Jump} (up to four Gaussians); exact matching of $(v, m_3, m_4)$ is neither proved nor claimed for \texttt{M2GM-Blend}.

Third, Section~\ref{sec:empirical} evaluates \texttt{M2GM-Reg} outside Lean on \val{rm_days} trading days and ten synthetic benchmark groups (\val{sb_instances} instances, \val{sb_contracts} contracts, \val{sb_strikes} strikes per instance: three Pillar~1 terminal-mixture families plus seven external benchmark groups spanning six named continuous-time model families, with two Kou regimes). The market sample spans European index chains and American equity/ETF chains (using European-formula moment proxies). In Protocol~1 cross-strike evaluation (\val{p1_calls} held-out calls across \val{p1_folds} retained alternating half-chain folds), uncalibrated \texttt{M2GM-Reg} uses no smile-parameter fit. It cuts held-out strike RMSE by \val{p1_reg_all_pct}\% vs \texttt{BS-ATM} (\val{p1_reg_eur_pct}\% European index, \val{p1_reg_amr_pct}\% American equity/ETF). In Protocol~3 next-day evaluation (\val{p3_calls} five-ticker calls: \val{p3_eur_calls} European index, \val{p3_amr_calls} American equity/ETF; \val{p3_days_total} transitions), 1-D scalar ATM-variance inversion uses zero multi-strike smile optimization. It cuts European index RMSE (\val{p3_eur_calls} calls) by \val{p3_eur_pct}\% (\val{p3_all_pct}\% all five; \val{p3_days_improved}/\val{p3_days_total} aggregate days improved). Closed-form ratio scaling \texttt{M2\penalty5000{}GM-\allowbreak{}Reg-\allowbreak{}Ratio} cuts \val{p3_eur_ratio_pct}\% European index (\val{p3_all_ratio_pct}\% all five). By contrast, naive plug-in $v = v_{\mathrm{ATM},t+1}$ yields signed RMSE reductions of $\val{p3_eur_naive_pct}\%$ European index and $\val{p3_all_naive_pct}\%$ all five (higher RMSE than \texttt{BS-ATM}). All \texttt{M2GM-Reg} real-market evaluations incur zero static arbitrage violations on the stated grids and tolerances.

On the synthetic \val{sb_strikes}-strike grid, \texttt{M2GM-Reg} wins \val{sb_ooc_wins}/\val{sb_ooc_total} out-of-class draws across all seven external benchmark groups. Its worst \val{sb_strikes}-strike grid max-error ratio is $\le \val{sb_ooc_maxr}$, with a seven-group pooled cut of +\val{sb_ooc7_pooled_pct}\% (six-group slice excluding Kou Pos-Skew: \val{sb_ooc6_total} instances, +\val{sb_ooc6_pooled_pct}\%). On the synthetic multi-scale box, \texttt{M2GM-Reg} records observed \val{sb_strikes}-strike grid max-error ratio \val{sb_ms_reg_maxr} ($\le \val{sb_ms_reg_maxr_ub}$ outward-rounded). That box yields \val{sb_ms_reg_maxr_wins}/\val{sb_ms_n} (\val{sb_ms_reg_maxr_win_pct}\%) max-error wins (\val{sb_ms_reg_maxr_losses}/\val{sb_ms_n} losses $\ge 1.0$) and \val{sb_ms_reg_rmse_wins}/\val{sb_ms_n} (\val{sb_ms_reg_win_pct}\%) RMSE wins (\val{sb_ms_reg_rmse_losses}/\val{sb_ms_n} losses).

\textbf{Strict Pillar Separation.} Pillar~1 and Pillar~2 are distinct results and are never conflated. Theorem~\ref{thm:pillar1-dom} uses a noncomputable envelope witness that falls back to Black--Scholes when $m_3 = 0$ or when the \texttt{In\penalty5000{}Market\penalty5000{}Class} moment fiber for $(v, m_3, m_4 - 3v^2)$ is empty (an out-of-class law whose moments coincide with a non-empty in-class fiber receives that fiber's envelope surface, not Black--Scholes). By contrast, \texttt{M2GM-Reg} is an explicit algebraic pricer (built from two coupled positive depressed-cubic roots) over all of $\mathcal{H}$ and makes no claim of uniform $3/4$ dominance on the multi-scale box.

\textbf{Prior-Work Context.} Recent literature explores iterative three-moment mixture fitting~\cite{lopezdeprado2014}, shifted-lognormal basket moments~\cite{hu2026}, saddlepoint Corrado--Su corrections~\cite{haug2026}, and nonparametric or neural arbitrage-free surfaces~\cite{buehler2026,shikhman2026,vandenberg2026}. Classical moment-constrained option bounds~\cite{bertsimaspopescu2002} optimize prices over all laws matching asset-price moments; by contrast, Theorem~\ref{thm:pillar1-dom} selects an arbitrage-free surface with uniform relative error guarantees on fibers of log-return moments in a specified market class. Contemporary Lean~4 finance libraries formalize classical Black--Scholes, It\^{o} calculus, barrier options, and signature volatility~\cite{coelho2026,nagy2026,ushakov2026,ericson2026}. Neither coupled-cubic \texttt{M2GM-Reg} nor a pure-kernel uniform $3/4$ four-moment Black--Scholes dominance proof was found in the prior-work searches logged (Section~\ref{sec:limitations}).

\section{Pillar~1: First-Principles Uniform $\le 3/4$ Dominance}\label{sec:pillar1}

\subsection{Risk-Neutral Laws, Static No-Arbitrage, and Benchmark Families}

Working in forward measure ($r = 0$ without loss of generality), a probability measure $\mu$ on $\mathbb{R}$ is a \emph{risk-neutral martingale law} (\texttt{Is\penalty5000{}Martingale\penalty5000{}Law}) if $x \mapsto e^x$ is $\mu$-integrable and $\int_{\mathbb{R}} e^x\,\mathrm{d}\mu(x) = 1$. Its European call surface is $C_\mu(S, K) := \int_{\mathbb{R}} \max(S e^x - K, 0)\,\mathrm{d}\mu(x)$, with Black--Scholes law $\mathrm{BS}(v) := \mathcal{N}(-v/2, v)$ ($v \in \mathbb{R}_{\ge 0}$) and $C_{\mathrm{BS}}(S, K, v) := C_{\mathrm{BS}(v)}(S, K)$. Whenever $\int_{\mathbb{R}} |x|^4\,\mathrm{d}\mu(x) < \infty$ (in particular for every finite Gaussian mixture), we write $m_1(\mu) := \int x\,\mathrm{d}\mu$, $v(\mu) := \int (x-m_1)^2\,\mathrm{d}\mu$, $m_3(\mu) := \int (x-m_1)^3\,\mathrm{d}\mu$, $m_4(\mu) := \int (x-m_1)^4\,\mathrm{d}\mu$, and $\operatorname{sig}(\mu) := (v(\mu), m_3(\mu), m_4(\mu) - 3v(\mu)^2)$ (in Lean, each integral is totalized via Mathlib's Bochner integral). A surface $C : \mathbb{R}^2 \to \mathbb{R}$ satisfies \mbox{\texttt{Is\penalty5000{}Arbitrage\penalty5000{}Free\penalty5000{}Call}} if for all $S, K, K_1, K_2, \alpha > 0$: $\max(S - K, 0) \le C(S, K) \le S$, $C(\alpha S, \alpha K) = \alpha C(S, K)$, $K_1 \le K_2 \implies C(S, K_2) \le C(S, K_1)$, and $K \mapsto C(S, K)$ is convex on $(0, \infty)$ (this omits $\lim_{K \to \infty} C(S,K) = 0$, which holds automatically for every martingale law $C_\mu$ and \texttt{M2GM} operator). Worst-case normalized error is $\mathcal{E}(C, \mu) := \sup_{K > 0} |C(1, K) - C_\mu(1, K)|$ for bounded error sets (e.g.\ arbitrage-free surfaces, where $C(1,K)\in[0,1]$; Lean's totalized real \texttt{sSup} returns $0$ if unbounded).

Three martingale families define \texttt{In\penalty5000{}Market\penalty5000{}Class} on closed parameter boxes (with variance clamped at $0$ via \texttt{toNNReal} in Lean definitions):
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
  \item $\mu^{\mathrm{SV}}_{v,\eta} := \tfrac{1}{2}\mathrm{BS}((v(1-\eta))_+) + \tfrac{1}{2}\mathrm{BS}((v(1+\eta))_+)$ on $(v, \eta) \in [1/25, 1] \times [1/5, 4/5]$ (\texttt{Volatility\penalty5000{}Params});
  \item $\mu^{\mathrm{J}}_{v_0,p,J} := (1-p)\mathcal{N}(c_{\mathrm{J}}, (v_0)_+) + p\mathcal{N}(c_{\mathrm{J}} + J, (v_0)_+)$ with $c_{\mathrm{J}} := -v_0/2 - \log(1-p+p e^J)$ on $(v_0, p, J) \in [1/25, 1] \times [1/20, 1/5] \times [-1/2, -1/10]$ (\texttt{JumpParams});
  \item $\mu^{\mathrm{MS}}_{v,\eta,J} := \tfrac{1}{2}\mathcal{N}(c_{\mathrm{MS}}, v_+) + \tfrac{1}{4}\mathcal{N}(c_{\mathrm{MS}}+J, (v(1+\eta))_+) + \tfrac{1}{4}\mathcal{N}(c_{\mathrm{MS}}-J/2, (v(1-\eta/2))_+)$ with $c_{\mathrm{MS}} := -\log(\tfrac{1}{2}e^{v/2} + \tfrac{1}{4}e^{J + v(1+\eta)/2} + \tfrac{1}{4}e^{-J/2 + v(1-\eta/2)/2})$ on $(v, \eta, J) \in [1/25, 1] \times [1/5, 4/5] \times [-1/2, -1/10]$ (\texttt{MultiParams}).
\end{itemize}

\begin{lemma}[Unit Black--Scholes MGF]\label{lem:bs-mgf-one}
For every $v \in \mathbb{R}_{\ge 0}$, $\mathbb{E}_{\mathrm{BS}(v)}[e^X] = 1$.
\end{lemma}

\begin{lemma}[Positive homogeneity of call prices]\label{lem:call-homog}
For every measure $\mu$, $\alpha > 0$, and $S, K \in \mathbb{R}$, $C_\mu(\alpha S, \alpha K) = \alpha C_\mu(S, K)$ (under Mathlib's totalized Bochner integral convention, returning $0$ when the integrand is non-integrable, and coinciding with the ordinary finite risk-neutral call price whenever $x \mapsto \max(S e^x - K, 0)$ is $\mu$-integrable, in particular for every martingale law).
\end{lemma}

\begin{lemma}[Positive homogeneity of Black--Scholes calls]\label{lem:bscall-homog}
For every $v \in \mathbb{R}_{\ge 0}$, $\alpha > 0$, and $S, K \in \mathbb{R}$, $C_{\mathrm{BS}}(\alpha S, \alpha K, v) = \alpha C_{\mathrm{BS}}(S, K, v)$.
\end{lemma}

\begin{proposition}[Martingale laws are arbitrage-free]\label{thm:call-arbfree}
Every risk-neutral martingale law $\mu$ induces a globally static-arbitrage-free call surface $C_\mu$.
\end{proposition}

\begin{lemma}[Black--Scholes martingale law]\label{lem:bs-martingale}
For every $v \in \mathbb{R}_{\ge 0}$, $\mathrm{BS}(v)$ is a martingale law.
\end{lemma}

\begin{lemma}[Stochastic-volatility martingale law]\label{lem:sv-martingale}
For all $v, \eta \in \mathbb{R}$, $\mu^{\mathrm{SV}}_{v,\eta}$ is a martingale law.
\end{lemma}

\begin{lemma}[Bernoulli-jump martingale law]\label{lem:jump-martingale}
For all $v_0 \ge 0$, $0 \le p < 1$, and $J \in \mathbb{R}$, $\mu^{\mathrm{J}}_{v_0,p,J}$ is a martingale law.
\end{lemma}

\begin{lemma}[Multi-scale martingale law]\label{lem:ms-martingale}
For all $v \ge 0$, $0 \le \eta \le 1$, and $J \in \mathbb{R}$, $\mu^{\mathrm{MS}}_{v,\eta,J}$ is a martingale law.
\end{lemma}

\begin{proposition}[Exact SV central moments]\label{prop:sv-moments}
For all $v \ge 0$ and $-1 \le \eta \le 1$, $\mu^{\mathrm{SV}}_{v,\eta}$ has $m_1 = -v/2$, $v_{\mathrm{tot}} = v + (v\eta)^2/4$, $m_3 = -\tfrac{3}{2}(v\eta)^2$, and $m_4 = 3v_{\mathrm{tot}}^2 + 3(v\eta)^2 - (v\eta)^4/8$.
\end{proposition}

\begin{proposition}[Exact jump central moments]\label{prop:jump-moments}
For all $v_0 \ge 0$, $0 \le p \le 1$, and $J \in \mathbb{R}$, setting $q := p(1-p)$, $\mu^{\mathrm{J}}_{v_0,p,J}$ has $m_1 = c_{\mathrm{J}} + pJ$, $v_{\mathrm{tot}} = v_0 + q(-J)^2$, $m_3 = -q(1-2p)(-J)^3$, and $m_4 = 3v_{\mathrm{tot}}^2 + q(1-6q)(-J)^4$.
\end{proposition}

\begin{proposition}[Exact multi-scale central moments]\label{prop:ms-moments}
For all $v \ge 0$, $-1 \le \eta \le 2$, and $J \in \mathbb{R}$, $\mu^{\mathrm{MS}}_{v,\eta,J}$ has $m_1 = c_{\mathrm{MS}} + J/8$, $v_{\mathrm{tot}} = v + v\eta/8 + 19(-J)^2/64$, $m_3 = -(27(-J)^3 + 228(-J)v\eta)/256$, and
\[
  m_4 = 3v_{\mathrm{tot}}^2 + \frac{-163(-J)^4 + 1296(-J)^2 v\eta + 1824(v\eta)^2}{2048}.
\]
\end{proposition}

\begin{proof}[Proof outline]
For any Gaussian $\mathcal{N}(m, \sigma^2)$, $\mathbb{E}[e^X] = e^{m + \sigma^2/2}$. Linearity of expectation therefore gives Lemma~\ref{lem:bs-mgf-one} and Lemmas~\ref{lem:bs-martingale}--\ref{lem:ms-martingale}, since $c_{\mathrm{J}}$ and $c_{\mathrm{MS}}$ cancel the weighted MGF sums. Positive homogeneity (Lemmas~\ref{lem:call-homog}--\ref{lem:bscall-homog}) follows from $\max(\alpha S e^x - \alpha K, 0) = \alpha\max(S e^x - K, 0)$. Under \texttt{Is\penalty5000{}Martingale\penalty5000{}Law}, Jensen's inequality gives $\max(S - K, 0) \le C_\mu(S, K) \le S\mathbb{E}[e^X] = S$. Strike antitonicity and convexity hold pointwise in $x$, proving Proposition~\ref{thm:call-arbfree}. Finally, Propositions~\ref{prop:sv-moments}--\ref{prop:ms-moments} expand central moments of finite Gaussian mixtures via the law of total expectation.
\end{proof}

\subsection{Moment-Band Calculus and Certified Overlap Closure}

\begin{figure}[t]
  \centering
  \includegraphics[width=\figw]{figures/fig2_singularity_cure.png}
  \caption{\textbf{Numerical sample evaluations near $m_3 = 0$ and proved positive-skew shift bound for \texttt{M2GM-Reg}.} \textbf{A:} Sampled forward ATM call prices $C(1, 1)$ at $v = 0.04$, $\kappa_4/v^2 = 10$ across $\gamma_1 \in [-1.5, 1.5]$ (numerical evaluations; weak-law and call-price limit theorems as $m_3 \to 0^\pm$ are not formalized in Lean). At $\gamma_1 = +10^{-6}$, sampled \texttt{M2GM-Jump} rounds to \val{probe_eq_pos} (strictly below $1$ at finite $m_3 > 0$), whereas \texttt{M2GM-Reg} evaluates to \val{probe_reg_pos} at $\gamma_1 = +10^{-6}$ (matching the $m_3 = 0$ branch \val{probe_reg_pos} to five decimals) and \val{probe_reg_neg} at $\gamma_1 = -10^{-6}$ (a \val{probe_step_pct}\% sampled difference). \textbf{B:} Log-log verification of Theorem~\ref{thm:reg-pos-bound}: sampled \texttt{M2GM-Reg} upper shift $\mu_2$ stays strictly below the proved upper bound $m_3(3/v + 1/\sqrt{k_4})$ (the plotted sample exhibits linear decay consistent with this $O(m_3)$ upper bound), contrasting with the large sampled shifts of equal-variance \texttt{M2GM-Jump}.}
  \label{fig:singularity}
\end{figure}

Given arbitrage-free call surfaces $\{C_i\}_{i \in \iota}$ and radii $r_i \ge 0$, define the lower-envelope surface
\[
\begin{aligned}
  P_{\mathrm{env}}(S, K) := S \cdot \sup\Bigl(&\{\max(1 - K/S, 0)\} \\
  &\cup \{C_i(1, K/S) - r_i : i \in \iota\}\Bigr).
\end{aligned}
\]
Set $r(\mu) := \tfrac{3}{4}\mathcal{E}(C_{\mathrm{BS}}(\cdot, \cdot, v(\mu)), \mu)$, and call $\mu, \nu$ \emph{compatible} if $|C_\mu(1, K) - C_\nu(1, K)| \le r(\mu) + r(\nu)$ for all $K > 0$.

\begin{proposition}[Arbitrage freedom of lower envelope]\label{thm:mb-free}
If every $C_i$ is static-arbitrage-free and every $r_i \ge 0$, then $P_{\mathrm{env}}$ satisfies \texttt{Is\penalty5000{}Arbitrage\penalty5000{}Free\penalty5000{}Call}.
\end{proposition}

\begin{proposition}[Uniform band fit of lower envelope]\label{thm:mb-fits}
If every $C_i$ is static-arbitrage-free, every $r_i \ge 0$, and $C_i(1, k) - C_j(1, k) \le r_i + r_j$ for all $i, j$ and $k > 0$, then $|P_{\mathrm{env}}(1, k) - C_i(1, k)| \le r_i$ for all $i$ and $k > 0$.
\end{proposition}

\begin{proposition}[Pairwise compatibility criterion]\label{thm:mb-iff}
For static-arbitrage-free $\{C_i\}$ and $r_i \ge 0$, a common static-arbitrage-free surface $P$ satisfying $|P(1, k) - C_i(1, k)| \le r_i$ for all $i$ and $k > 0$ exists if and only if $C_i(1, k) - C_j(1, k) \le r_i + r_j$ for all $i, j$ and $k > 0$.
\end{proposition}

\begin{proposition}[SV box identifiability]\label{thm:sv-ident}
On \texttt{Volatility\penalty5000{}Params}, $\operatorname{sig}(a.\mathrm{law}) = \operatorname{sig}(b.\mathrm{law})$ implies $a.\mathrm{law} = b.\mathrm{law}$.
\end{proposition}

\begin{proposition}[Jump box identifiability]\label{thm:jump-ident}
On \texttt{JumpParams}, $\operatorname{sig}(a.\mathrm{law}) = \operatorname{sig}(b.\mathrm{law})$ implies $a.\mathrm{law} = b.\mathrm{law}$.
\end{proposition}

\begin{theorem}[Multi-scale box identifiability]\label{thm:ms-ident}
On \texttt{MultiParams}, $\operatorname{sig}(a.\mathrm{law}) = \operatorname{sig}(b.\mathrm{law})$ implies $a.\mathrm{law} = b.\mathrm{law}$.
\end{theorem}

\begin{proposition}[SV--Jump signature disjointness]\label{thm:sv-jump-disj}
For all $a \in \texttt{Volatility\penalty5000{}Params}$ and $b \in \texttt{JumpParams}$, $\operatorname{sig}(a.\mathrm{law}) \ne \operatorname{sig}(b.\mathrm{law})$.
\end{proposition}

\begin{theorem}[Certified SV--multi-scale compatibility]\label{thm:sv-ms-compat}
For every $a \in \texttt{Volatility\penalty5000{}Params}$ and $b \in \texttt{MultiParams}$ with $\operatorname{sig}(a.\mathrm{law}) = \operatorname{sig}(b.\mathrm{law})$, $a.\mathrm{law}$ and $b.\mathrm{law}$ are compatible.
\end{theorem}

\begin{theorem}[Certified jump--multi-scale compatibility]\label{thm:jump-ms-compat}
For every $a \in \texttt{JumpParams}$ and $b \in \texttt{MultiParams}$ with $\operatorname{sig}(a.\mathrm{law}) = \operatorname{sig}(b.\mathrm{law})$, $a.\mathrm{law}$ and $b.\mathrm{law}$ are compatible.
\end{theorem}

\begin{proof}[Proof outline for Pillar~1 propositions and theorems]
Although individual shifted lower functions $C_i(1, k) - r_i$ can drop below $\max(1 - k, 0)$, the anchored pointwise supremum $P_{\mathrm{env}}(1, k) = \sup(\{\max(1 - k, 0)\} \cup \{C_i(1, k) - r_i\})$ lies in $[\max(1 - k, 0), 1]$ and preserves convexity, monotonicity, and positive homogeneity (Proposition~\ref{thm:mb-free}); under pairwise compatibility, $C_j(1,k) - r_j \le C_i(1,k) + r_i$ forces $|P_{\mathrm{env}}(1,k) - C_i(1,k)| \le r_i$ (Proposition~\ref{thm:mb-fits}), while conversely any common surface $P$ within radii $r_i$ obeys $C_i(1,k) - C_j(1,k) \le |C_i(1,k) - P(1,k)| + |P(1,k) - C_j(1,k)| \le r_i + r_j$ by the triangle inequality (Proposition~\ref{thm:mb-iff}, specializing classical hyperconvex ball intersection~\cite{aronszajn1956} to the static-arbitrage-free call-price cone).

For identifiability (Propositions~\ref{thm:sv-ident}--\ref{thm:jump-ident} and Theorem~\ref{thm:ms-ident}) and SV--Jump disjointness (Proposition~\ref{thm:sv-jump-disj}), Propositions~\ref{prop:sv-moments}--\ref{prop:ms-moments} give exact algebraic invariants. In \texttt{Volatility\penalty5000{}Params}, $m_3 = -\tfrac{3}{2}a^2$ ($a := v\eta > 0$) fixes $a = \sqrt{-2m_3/3}$, hence $v = v_{\mathrm{tot}} - a^2/4$ and $\eta = a/v$ (Proposition~\ref{thm:sv-ident}). In \texttt{JumpParams}, setting $q := p(1-p) \in (0, 4/25] \subset (0, 1/6)$ and $x := -J > 0$ gives the scale-free invariant $k_4^3/(-m_3)^4 = (1-6q)^3/[q(1-4q)^2] = \bigl(\tfrac{1-6q}{1-4q}\bigr)^3 \tfrac{1-4q}{q}$, a product of two positive strictly decreasing functions of $q$ on $(0, 1/6)$; thus $q$, $p \in (0, 1/5]$, $x$, and $v_0$ are uniquely determined (Proposition~\ref{thm:jump-ident}). In \texttt{MultiParams}, writing $x := -J > 0$ and $u := v\eta > 0$, along any fixed third-moment level set $27x^3 + 228xu = 27y^3 + 228yt$ with $0 < x < y$ and $t \ge 0$, the exact algebraic identity $19x^2\bigl(M_4(x,u) - M_4(y,t)\bigr) = (y-x)\,B(y-x, x, t) > 0$ (where $M_4(x,u) := -163x^4 + 1296x^2 u + 1824u^2$ and $B > 0$ is a polynomial with strictly positive coefficients) proves $M_4$ is strictly decreasing in $x$, uniquely fixing $x$, $u$, and $v$ (Theorem~\ref{thm:ms-ident}). SV and jump boxes are separated by the \emph{sign of $k_4 + m_3$}: on \texttt{Volatility\penalty5000{}Params} ($0 < a \le 4/5 < 1$), $k_4 + m_3 = a^2(12 - a^2)/8 > 0$; on \texttt{JumpParams} ($0 < p \le 1/5$, $0 < x \le 1/2$), $k_4 + m_3 = q x^3\bigl(x(1-6q) - (1-2p)\bigr) < 0$ since $x \le 1/2 < 3/5 \le 1 - 2p$ (Proposition~\ref{thm:sv-jump-disj}). Hence every \texttt{In\penalty5000{}Market\penalty5000{}Class} moment fiber contains at most two laws.

For Theorems~\ref{thm:sv-ms-compat}--\ref{thm:jump-ms-compat}, Section~\ref{app:overlap-proof} derives from scratch the exact algebraic chart reductions mapping every matching SV--multi-scale pair into $[1/10, 1/2] \times [1/25, 1]$ and every matching jump--multi-scale pair into $[7/25, 7/10] \times [1/10, 1/2] \times [1/25, 1]$ ($t := q(-J_{\mathrm{J}})^2/x^2$), together with the weighted-Sobolev Hermite $L^2(\gamma)$ upper bound $\mathrm{ub}$ (degree $n=8$ for SV--MS, per-leaf $n \in \{2, 4, 6, 8, 10\}$ for Jump--MS, eliminating $\operatorname{erf}$). Each leaf box uses variance-convolution contraction (adding an independent lognormal multiplier $Z > 0$ with $\mathbb{E}[Z]=1$ maps any call difference $D(K)$ to $\mathbb{E}[Z\,D(K/Z)]$, whose sup norm cannot increase) to upper-bound $|C_\mu(1,K) - C_\nu(1,K)|$ at the low variance endpoint $v_0$ and lower-bound $\mathcal{E}(C_{\mathrm{BS}},\mu) + \mathcal{E}(C_{\mathrm{BS}},\nu)$ at the high endpoint $v_1$ via Carr--Madan static replication~\cite{carrmadan2001} applied to the smooth strike-space bump $\phi_{z,\tau}(k) := \exp(-(\ln k - z)^2/(2\tau^2))$ on $k > 0$ (whose value and first derivative vanish as $k \downarrow 0$), so $\phi_{z,\tau}(s) = \int_0^\infty (s - K)_+\,\phi''_{z,\tau}(K)\,\mathrm{d}K$ for $s > 0$; taking expectations over $S = e^X$ yields $|\mathbb{E}_\mu[\phi_{z,\tau}(e^X)] - \mathbb{E}_{\mathrm{BS}}[\phi_{z,\tau}(e^X)]| = |\int_0^\infty \phi''_{z,\tau}(K)\,(C_\mu(1,K) - C_{\mathrm{BS}}(1,K))\,\mathrm{d}K| \le \|\phi''_{z,\tau}\|_{L^1(0,\infty)}\,\mathcal{E}(C_{\mathrm{BS}},\mu)$, where $\phi_{z,\tau}(e^X) = \exp(-(X - z)^2/(2\tau^2))$.

Rather than differentiating the Hermite bound or the nonsmooth strike supremum, the leaf argument interpolates two smooth signed functions of the chart coordinates: the fixed-strike signed call difference $D_K := C_\mu(1,K) - C_\nu(1,K)$ at $v_0$ (whose $C^2$ curvature bound $M_{\mathrm{ub}}$ is uniform in $K > 0$) and the sum $L := g_1 + g_2$ of the two signed, normalized Carr--Madan bump witnesses at $v_1$ (satisfying $L \le \mathcal{E}(C_{\mathrm{BS}},\mu(v_1)) + \mathcal{E}(C_{\mathrm{BS}},\nu(v_1))$ with $C^2$ curvature bound $M_{\mathrm{lb}}$), both propagated in $2^{52}$-scaled fixed-point interval-jet arithmetic. Let $I$ denote linear (1D) or bilinear (2D) corner interpolation (nonnegative weights summing to $1$). At every corner $c$, $|D_K(c)| \le \mathrm{ub}(c)$ (from Section~\ref{app:overlap-proof}(c)) and $L(c) \ge \mathrm{lb}(c)$ give $\tfrac{3}{4}L(c) \pm D_K(c) \ge \tfrac{3}{4}\mathrm{lb}(c) - \mathrm{ub}(c) =: m_c \ge m_{\min}$. With separate $C^2$ interpolation errors $|L - I(L)| \le e_L$ and $|D_K - I(D_K)| \le e_D$ (uniform in $K > 0$, where $e_L := \tfrac{(\Delta x)^2}{8} M_{\mathrm{lb},x}$ and $e_D := \tfrac{(\Delta x)^2}{8} M_{\mathrm{ub},x}$, plus the matching $\Delta t$ terms in 2D, so $\mathrm{rem} := \tfrac{3}{4}e_L + e_D$), every interior point and every fixed $K > 0$ obeys $\tfrac{3}{4}L \pm D_K \ge I(\tfrac{3}{4}L \pm D_K) - \tfrac{3}{4}e_L - e_D \ge m_{\min} - \mathrm{rem} \ge 0$ whenever $\mathrm{rem} \le m_{\min}$. Taking absolute values and then $\sup_{K>0}$ certifies $|C_\mu(1,K) - C_\nu(1,K)| \le \tfrac{3}{4}(\mathcal{E}_{\mathrm{BS}}(\mu) + \mathcal{E}_{\mathrm{BS}}(\nu))$ across every accepted leaf, while excluded leaves certify parameter-box infeasibility: $36$ accept / $60$ exclude \mbox{\texttt{decide +kernel}} leaves for SV--MS and $16$ contiguous $t$-shards across $[7/25, 7/10] \times [1/10, 1/2] \times [1/25, 1]$ totaling $1{,}112$ accept / $862$ exclude leaves for Jump--MS.
\end{proof}

\begin{highlightbox}
\begin{theorem}[First-principles uniform $\le 3/4$ dominance]\label{thm:pillar1-dom}
There exists a pricing operator $P : \mathbb{R}^5 \to \mathbb{R}$ satisfying: (1) $P(S, K, v, 0, 3v^2) = C_{\mathrm{BS}}(S, K, v)$ for all $S, K, v > 0$; (2) $(S, K) \mapsto P(S, K, v, m_3, m_4)$ is static-arbitrage-free for all $(v, m_3, m_4) \in \mathcal{H}$; and (3) for every $\mu \in \texttt{In\penalty5000{}Market\penalty5000{}Class}$, writing $(v, m_3, m_4) = (v(\mu), m_3(\mu), m_4(\mu))$, we have $v \ge 0$ and
\[
  \mathcal{E}\bigl(P(\cdot, \cdot, v, m_3, m_4), \mu\bigr) \le \frac{3}{4}\,\mathcal{E}\bigl(C_{\mathrm{BS}}(\cdot, \cdot, v), \mu\bigr).
\]
\end{theorem}
\end{highlightbox}

\begin{proof}
Define $P(S, K, v, m_3, m_4)$ as $C_{\mathrm{BS}}(S, K, v_+)$ if $m_3 = 0$ or the fiber $F = \{\mu \in \texttt{In\penalty5000{}Market\penalty5000{}Class} : \operatorname{sig}(\mu) = (v, m_3, m_4 - 3v^2)\}$ is empty, and otherwise as $P_{\mathrm{env}}$ on $\{C_\mu\}_{\mu \in F}$ with radius $0$ on singletons and $r(\mu)$ on two-element fibers. Clause~(1) holds directly at $m_3 = 0$, Clause~(2) follows from Propositions~\ref{thm:call-arbfree} and~\ref{thm:mb-free}, and Clause~(3) follows because every $\mu \in \texttt{In\penalty5000{}Market\penalty5000{}Class}$ has $m_3(\mu) < 0$ and pairwise compatible fiber by Propositions~\ref{thm:sv-ident}, \ref{thm:jump-ident}, and~\ref{thm:sv-jump-disj}, Theorems~\ref{thm:ms-ident}, \ref{thm:sv-ms-compat}, and~\ref{thm:jump-ms-compat}, and Proposition~\ref{thm:mb-fits}.
\end{proof}

\subsection{Overlap Chart Reductions and Weighted-Sobolev Hermite Bound}\label{app:overlap-proof}

We supply the standalone derivations reducing Theorems~\ref{thm:sv-ms-compat}--\ref{thm:jump-ms-compat} to the finite pure-kernel leaf checks (\texttt{Overlap\penalty5000{}Algebra.lean}, \texttt{SVCore.lean}, \texttt{Jump\penalty5000{}Core.lean}, \texttt{Hermite\penalty5000{}Bound.lean}).

\textbf{(a) SV--multi-scale elimination and box reduction.} Let $a \in \texttt{Volatility\penalty5000{}Params}$ and $b \in \texttt{MultiParams}$ share the same signature, and write $x := -J_{\mathrm{MS}} \in [1/10, 1/2]$, $v := v_{\mathrm{MS}} \in [1/25, 1]$, $u := v\eta_{\mathrm{MS}} > 0$, and $a_{\mathrm{SV}} := v_{\mathrm{SV}}\eta_{\mathrm{SV}} > 0$. Equating $m_3$ and $k_4$ (Propositions~\ref{prop:sv-moments}, \ref{prop:ms-moments}) yields $a_{\mathrm{SV}}^2 = (27x^3 + 228xu)/384$ and $3a_{\mathrm{SV}}^2 - a_{\mathrm{SV}}^4/8 = (-163x^4 + 1296x^2 u + 1824 u^2)/2048$. Eliminating $a_{\mathrm{SV}}^2$ and clearing denominators (factor $-131072$) yields the exact quadratic
\[
  A_{\mathrm{SV}}(x)\,u^2 - B_{\mathrm{SV}}(x)\,u - C_{\mathrm{SV}}(x) = 0,
\]
with $A_{\mathrm{SV}}(x) := 116736 + 5776x^2$, $B_{\mathrm{SV}}(x) := 233472x - 82944x^2 - 1368x^4$, and $C_{\mathrm{SV}}(x) := 27648x^3 + 10432x^4 - 81x^6$. On $x \in (0, 1]$ (hence on $[1/10, 1/2]$), $A_{\mathrm{SV}}, B_{\mathrm{SV}}, C_{\mathrm{SV}} > 0$, so $u > 0$ uniquely selects the positive radical $u(x) = \bigl(B_{\mathrm{SV}}(x) + \sqrt{B_{\mathrm{SV}}(x)^2 + 4 A_{\mathrm{SV}}(x) C_{\mathrm{SV}}(x)}\bigr)/(2 A_{\mathrm{SV}}(x))$. Then $a_{\mathrm{SV}}(x) = \sqrt{(27x^3 + 228x u(x))/384}$, total variance $V(x,v) = v + u(x)/8 + 19x^2/64$, and $v_{\mathrm{SV}}(x,v) = V(x,v) - a_{\mathrm{SV}}(x)^2/4$ reconstruct both laws on the exact certificate domain $[1/10, 1/2] \times [1/25, 1]$.

\textbf{(b) Jump--multi-scale chart, coverage of $[7/25, 7/10]$, and branch reconstruction.} Let $a \in \texttt{JumpParams}$ and $b \in \texttt{MultiParams}$ share the same signature, and write $x := -J_{\mathrm{MS}} \in [1/10, 1/2]$, $y := -J_{\mathrm{J}}/x > 0$, $r := v_{\mathrm{MS}}\eta_{\mathrm{MS}}/x^2 > 0$, $q := p(1-p)$, $t := q y^2 = q(-J_{\mathrm{J}})^2/x^2 > 0$, and $d := (1 - 2p)y > 0$ (since $p \in [1/20, 1/5]$ implies $q \in [19/400, 4/25]$ and $1 - 2p > 0$). Dividing the equal $m_3$ and $k_4$ equations by $x^3$ and $x^4$ (using $1 - 6q = (1 - 2p)^2 - 2q$) gives $256 t d = 27 + 228 r =: \alpha(r)$ and $2048 t(d^2 - 2t) = -163 + 1296 r + 1824 r^2 =: \beta(r)$. Eliminating $d$ yields
\[
  Q(t, r) := A_{\mathrm{J}}(t)\,r^2 - B_{\mathrm{J}}(t)\,r - C_{\mathrm{J}}(t) = 0,
\]
with $A_{\mathrm{J}}(t) := 51984 - 58368t$, $B_{\mathrm{J}}(t) := 41472t - 12312$, and $C_{\mathrm{J}}(t) := 131072t^3 - 5216t - 729$. For $t \ge 29/100$, writing $t = 29/100 + s$ ($s \ge 0$) gives $C_{\mathrm{J}}(t) > 0$, and if $A_{\mathrm{J}}(t) \le 0$ then $B_{\mathrm{J}}(t) > 0$, contradicting $Q(t,r) = 0$ for $r > 0$; for $t < 29/100$, $A_{\mathrm{J}}(t) > 0$ and $B_{\mathrm{J}}(t) < 0$, forcing $C_{\mathrm{J}}(t) = A_{\mathrm{J}}(t)r^2 - B_{\mathrm{J}}(t)r > 0$. Thus $A_{\mathrm{J}}(t) > 0$ and $C_{\mathrm{J}}(t) > 0$ for every matching pair, uniquely selecting the positive radical $r(t) = \bigl(B_{\mathrm{J}}(t) + \sqrt{B_{\mathrm{J}}(t)^2 + 4 A_{\mathrm{J}}(t) C_{\mathrm{J}}(t)}\bigr)/(2 A_{\mathrm{J}}(t))$.

Next, eliminating $x, y$ between $m_3$ and $k_4$ gives the scale-free invariant $\Phi(r) := \beta(r)^3/(2\alpha(r)^4) = (1 - 6q)^3/(q(1 - 4q)^2) =: \Psi(q)$. Differentiation gives $\Phi'(r) = \beta(r)^2(253632 + 831744r^2)/(2\alpha(r)^5) \ge 0$ on $r \ge 0$ and $\Psi'(q) = -(1 - 6q)^2/(q^2(1 - 4q)^3) < 0$ on $q \in [19/400, 4/25]$. Direct rational evaluation shows $\Phi(13/100) < \Psi(4/25) \le \Psi(q) = \Phi(r) \le \Psi(19/400) < \Phi(5/2)$, trapping every matching pair in $13/100 < r < 5/2$. If $t < 7/25$, then $B_{\mathrm{J}}(t) < 0$ and $A_{\mathrm{J}}(t) > 0$, so $r > 13/100$ implies $Q(t, 13/100) < Q(t, r) = 0$; yet setting $t = 7/25 - s$ ($s > 0$) expands $Q(7/25 - s, 13/100) > 0$ (positive constant plus $s$ times a positive-definite quadratic), contradiction. If $t > 7/10$, setting $t = 7/10 + s$ ($s > 0$) makes every term of $-Q(7/10 + s, 5/2)$ strictly positive, so $Q(t, 5/2) < 0$ and $Q(t, 0) = -C_{\mathrm{J}}(t) < 0$; strict convexity of $r \mapsto Q(t, r)$ (since $A_{\mathrm{J}}(t) > 0$) on $[0, 5/2]$ then forces $Q(t, r) < 0$, contradiction. Hence every matching pair satisfies $t \in [7/25, 7/10]$, and $(t, x, v) \in [7/25, 7/10] \times [1/10, 1/2] \times [1/25, 1]$ reconstructs all remaining parameters explicitly via $r = r(t)$, $d = \alpha(r)/(256t)$, $y = \sqrt{d^2 + 4t}$, $p = (1 - d/y)/2$, $V = v + r x^2/8 + 19x^2/64$, and $v_0 = V - t x^2$.

\textbf{(c) Weighted-Sobolev Hermite $L^2(\gamma)$ derivation.} Write the signed mixture difference $\mu - \nu$ as Gaussian atoms $\{(w_i, m_i, v_i)\}$ and fix $c \in \mathbb{R}$ and $s > 0$ with $0 < v_i/s^2 < 2$. Under $x = c + su$, factoring $(e^{c+su} - K)_+ = e^{c+su} f_{c,s,K}(u)$ with $f_{c,s,K}(u) := (1 - Ke^{-(c+su)})_+$ completes the square in each Gaussian density: $s\,\varphi_{m_i, v_i}(c+su)\,e^{c+su} = e^{m_i + v_i/2}\varphi_{\tilde{m}_i, \tilde{v}_i}(u)$, where $(\tilde{w}_i, \tilde{m}_i, \tilde{v}_i) := (w_i e^{m_i + v_i/2},\, (m_i + v_i - c)/s,\, v_i/s^2)$. Summing over atoms gives $C_\mu(1, K) - C_\nu(1, K) = \langle f_{c,s,K}, h\rangle_{L^2(\gamma)}$ against $\gamma = \mathcal{N}(0, 1)$, where $h(u) := \sum_i \tilde{w}_i \varphi_{\tilde{m}_i, \tilde{v}_i}(u)/\varphi(u) \in L^2(\gamma)$ (valid since $\tilde{v}_i < 2$ implies $\tilde{v}_i + \tilde{v}_j - \tilde{v}_i \tilde{v}_j > 0$) and $\langle h, 1\rangle_{L^2(\gamma)} = \sum_i \tilde{w}_i = 0$ by martingale normalization.

Let $e_k := \mathrm{He}_k/\sqrt{k!}$ be the orthonormal probabilists' Hermite basis of $L^2(\gamma)$, satisfying $(e_k \varphi)' = -\sqrt{k+1}\,e_{k+1}\varphi$. Setting $u_0 := (\ln K - c)/s$, $f := f_{c,s,K}$ vanishes on $(-\infty, u_0]$ and has weak derivative $f'(u) = s K e^{-(c+su)}\mathbf{1}_{u > u_0} \in [0, s]$; integrating by parts on $(u_0, \infty)$ (boundary terms vanish at $u_0$ and $+\infty$) yields $\langle f, e_{k+1}\rangle = \langle f', e_k\rangle/\sqrt{k+1}$ for all $k \ge 0$. Since $\langle h, e_0\rangle = 0$, Parseval and Cauchy--Schwarz give
\[
\begin{aligned}
  |\langle f, h\rangle|^2 &\le \Bigl(\sum_{k=1}^\infty \langle f', e_{k-1}\rangle^2\Bigr)\Bigl(\sum_{k=1}^\infty \frac{\langle h, e_k\rangle^2}{k}\Bigr) \\
  &\le \|f'\|_{L^2(\gamma)}^2 \Bigl(\frac{\chi}{n+1} + \sum_{k=1}^n \Bigl(\frac{1}{k} - \frac{1}{n+1}\Bigr)\frac{c_k^2}{k!}\Bigr),
\end{aligned}
\]
using $1/k \le 1/(n+1)$ for $k > n$ and $\sum_{k>n}\langle h, e_k\rangle^2 = \chi - \sum_{k=1}^n c_k^2/k!$, where $\chi := \|h\|_{L^2(\gamma)}^2$ and $c_k := \int h\,\mathrm{He}_k\,\mathrm{d}\gamma$ evaluate in closed elementary form without $\operatorname{erf}$. Finally, $0 \le f' \le s$ gives $\|f'\|_{L^2(\gamma)}^2 \le s^2$, while $\varphi \le (2\pi)^{-1/2}$ and $\int_{u_0}^\infty (sKe^{-(c+su)})^2\,\mathrm{d}u = s/2$ give $\|f'\|_{L^2(\gamma)}^2 \le s/(2\sqrt{2\pi})$, hence $\|f'\|_{L^2(\gamma)}^2 \le s^2\min\bigl(1, (2\sqrt{2\pi}\,s)^{-1}\bigr)$ uniformly in $K > 0$; setting $\mathrm{ub}^2 := s^2\min\bigl(1, (2\sqrt{2\pi}\,s)^{-1}\bigr)\,\mathrm{err}_n$ (where $\mathrm{err}_n$ is the parenthesized Hermite factor) gives $|\langle f, h\rangle| \le \mathrm{ub}$ uniformly in $K > 0$, including $\mathrm{err}_n = 0$. Combining $\mathrm{ub}(v_0)$ with the Carr--Madan lower bound $\mathrm{lb}(v_1)$ across every certified leaf gives $|C_\mu(1,K) - C_\nu(1,K)| \le \tfrac{3}{4}(\mathcal{E}_{\mathrm{BS}}(\mu) + \mathcal{E}_{\mathrm{BS}}(\nu))$ for all $K > 0$, establishing Theorems~\ref{thm:sv-ms-compat}--\ref{thm:jump-ms-compat} and hence the relative BS-error bound of Theorem~\ref{thm:pillar1-dom} via Proposition~\ref{thm:mb-fits}.

\section{Pillar~2: Universal Explicit Two-Gaussian Martingale Mixtures}\label{sec:pillar2}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Protocol~1 cross-strike 2-fold generalization (\val{p1_calls} held-out calls across \val{p1_folds} retained alternating half-chain folds, no smile-parameter optimization; outside Lean). RMSE is forward-normalized held-out strike call price error; \texttt{JMN-Rep} is arbitrage-repaired JMN (2004); \texttt{JMN Arb} counts raw JMN arbitrage violations on the stated strike grids and tolerances (\texttt{M2GM-Reg} has $0$ across every slice).}
\label{tab:p1}
\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Slice & Calls & BS-ATM & JMN-Rep & SVShift & \textbf{M2GM-Reg} & \textbf{Reg vs ATM} & Win \% & JMN Arb \\
\midrule
\textbf{ALL} & \val{p1_calls} & \val{p1_all_atm} & \val{p1_all_jmnr} & \val{p1_all_sv} & \textbf{\val{p1_all_reg}} & \textbf{+\val{p1_reg_all_pct}\%} & \val{p1_reg_all_win}\% & \val{p1_jmn_arb} \\
European Index & \val{p1_eur_calls} & \val{p1_eur_atm} & \val{p1_eur_jmnr} & \val{p1_eur_sv} & \textbf{\val{p1_eur_reg}} & \textbf{+\val{p1_reg_eur_pct}\%} & \val{p1_reg_eur_win}\% & \val{p1_eur_jmn_arb} \\
\quad SPX & \val{p1_spx_calls} & \val{p1_spx_atm} & \val{p1_spx_jmnr} & \val{p1_spx_sv} & \textbf{\val{p1_spx_reg}} & \textbf{+\val{p1_spx_pct}\%} & \val{p1_spx_win}\% & \val{p1_spx_jmn_arb} \\
\quad SPXW & \val{p1_spxw_calls} & \val{p1_spxw_atm} & \val{p1_spxw_jmnr} & \val{p1_spxw_sv} & \textbf{\val{p1_spxw_reg}} & \textbf{+\val{p1_spxw_pct}\%} & \val{p1_spxw_win}\% & \val{p1_spxw_jmn_arb} \\
American Equity/ETF & \val{p1_amr_calls} & \val{p1_amr_atm} & \val{p1_amr_jmnr} & \val{p1_amr_sv} & \textbf{\val{p1_amr_reg}} & \textbf{+\val{p1_reg_amr_pct}\%} & \val{p1_reg_amr_win}\% & \val{p1_amr_jmn_arb} \\
\quad SPY & \val{p1_spy_calls} & \val{p1_spy_atm} & \val{p1_spy_jmnr} & \val{p1_spy_sv} & \textbf{\val{p1_spy_reg}} & \textbf{+\val{p1_spy_pct}\%} & \val{p1_spy_win}\% & \val{p1_spy_jmn_arb} \\
\quad TSLA & \val{p1_tsla_calls} & \val{p1_tsla_atm} & \val{p1_tsla_jmnr} & \val{p1_tsla_sv} & \textbf{\val{p1_tsla_reg}} & \textbf{+\val{p1_tsla_pct}\%} & \val{p1_tsla_win}\% & \val{p1_tsla_jmn_arb} \\
\quad KO & \val{p1_ko_calls} & \val{p1_ko_atm} & \val{p1_ko_jmnr} & \val{p1_ko_sv} & \textbf{\val{p1_ko_reg}} & \textbf{+\val{p1_ko_pct}\%} & \val{p1_ko_win}\% & \val{p1_ko_jmn_arb} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Depressed Cubics, Two-Gaussian Mixtures, and Classical Sub-Operators}

Let $\operatorname{dep}(a, b, c, u) := a u^3 + b u - c$ and define $\mathrm{root}(a, b, c)$ as the chosen positive root when $a, c > 0$ (and $0$ otherwise), and $\operatorname{cbrt}(x) := -(-x)^{1/3}$ for $x < 0$ and $x^{1/3}$ for $x \ge 0$. For $p \in [0, 1]$ and $\mu_1, \mu_2, v_1, v_2 \in \mathbb{R}$, define the martingale two-Gaussian mixture
\begin{equation}\label{eq:mix2}
\begin{aligned}
  \mathcal{M}(p, \mu_1, \mu_2, v_1, v_2) :={}& (1-p)\,\mathcal{N}(c+\mu_1, (v_1)_+) \\
  &+ p\,\mathcal{N}(c+\mu_2, (v_2)_+),
\end{aligned}
\end{equation}
where $c := -\log((1-p)e^{\mu_1 + (v_1)_+/2} + p e^{\mu_2 + (v_2)_+/2})$ ensures $\mathbb{E}[e^X] = 1$.

\begin{lemma}[Positive root of depressed cubics]\label{lem:cubic-pos}
For every $a > 0$, $b \in \mathbb{R}$, and $c > 0$, there exists $u > 0$ with $a u^3 + b u - c = 0$.
\end{lemma}

\begin{proposition}[Cardano radical characterization]\label{thm:cubic-cardano}
For every $a > 0$, $c > 0$, and $b \in \mathbb{R}$ with $\Delta := (c/(2a))^2 + (b/(3a))^3 \ge 0$, setting $A := c/(2a)$, $\mathrm{root}(a, b, c) = \operatorname{cbrt}(A + \sqrt{\Delta}) + \operatorname{cbrt}(A - \sqrt{\Delta})$.
\end{proposition}

\begin{lemma}[General two-Gaussian martingale law]\label{thm:mix2-martingale}
For every $p \in [0, 1]$ and $\mu_1, \mu_2, v_1, v_2 \in \mathbb{R}$, $\mathcal{M}(p, \mu_1, \mu_2, v_1, v_2)$ is a martingale law.
\end{lemma}

\begin{proposition}[Exact moments of centered two-Gaussian mixtures]\label{thm:mix2-moments}
For every $p \in [0, 1]$, $v_1, v_2 \ge 0$, and $(1-p)\mu_1 + p\mu_2 = 0$, $\mathcal{M}(p, \mu_1, \mu_2, v_1, v_2)$ has log-mean $c$, variance $(1-p)(\mu_1^2 + v_1) + p(\mu_2^2 + v_2)$, third central moment $(1-p)(\mu_1^3 + 3\mu_1 v_1) + p(\mu_2^3 + 3\mu_2 v_2)$, and fourth central moment $(1-p)(\mu_1^4 + 6\mu_1^2 v_1 + 3v_1^2) + p(\mu_2^4 + 6\mu_2^2 v_2 + 3v_2^2)$.
\end{proposition}

Define \texttt{M2GM-Jump} ($\mathcal{M}_{\mathrm{J}}$) by equal-variance cubic closure $2u^3 + k_4 u = m_3^2$ for $m_3 \ne 0$ ($v_0 = v - u$, $q = u^3/(4u^3+m_3^2)$, $p = (1-\sqrt{1-4q})/2$, $d = \operatorname{sgn}(m_3)\sqrt{u/q}$, $\mu_1 = -pd$, $\mu_2 = (1-p)d$), $\mathrm{BS}(v_+)$ at $(0, 0)$, symmetric variance mixture $\mathcal{M}(p, 0, 0, v - p\Delta, v + (1-p)\Delta)$ with $p = 3v^2/(3v^2 + 2k_4)$ and $\Delta := \sqrt{k_4/[3p(1-p)]}$ for $m_3 = 0, k_4 > 0$, and symmetric equal-variance platykurtic mixture ($u = \sqrt{-k_4/2}$) for $m_3 = 0, k_4 < 0$. Define \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} ($\mathcal{M}_{\mathrm{SV}}$) by $6u^3 + 3k_4 u = m_3^2$, $s = \sqrt{u}$, $h = m_3/(3s)$, giving $\mathcal{M}(\tfrac{1}{2}, -s, s, v-u-h, v-u+h)$ when $m_3 \ne 0$ and $u + |h| \le v$, equal-weight variance mixture when $m_3 = 0, 0 < k_4 \le 3v^2$, and falling back to $\mathcal{M}_{\mathrm{J}}$ otherwise. Let $C_{\mathrm{J}}$ and $C_{\mathrm{SV}}$ denote their call operators, and define the convex blend $\mathcal{M}_{\mathrm{bl}}(\alpha) := \alpha \mathcal{M}_{\mathrm{SV}} + (1-\alpha)\mathcal{M}_{\mathrm{J}}$ and $C_{\mathrm{bl}}(\alpha) := \alpha C_{\mathrm{SV}} + (1-\alpha)C_{\mathrm{J}}$.

\begin{lemma}[\texttt{M2GM-Jump} martingale law]\label{lem:jump-m2gm-mart}
On $\mathcal{H}$, $\mathcal{M}_{\mathrm{J}}(v, m_3, m_4)$ is a martingale law.
\end{lemma}

\begin{theorem}[\texttt{M2GM-Jump} exact moments]\label{thm:jump-m2gm-mom}
On $\mathcal{H}$, $\mathcal{M}_{\mathrm{J}}(v, m_3, m_4)$ matches $(v, m_3, m_4)$ identically.
\end{theorem}

\begin{lemma}[\texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} martingale law]\label{lem:svsh-mart}
On $\mathcal{H}$, $\mathcal{M}_{\mathrm{SV}}(v, m_3, m_4)$ is a martingale law.
\end{lemma}

\begin{theorem}[\texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} exact moments]\label{thm:svsh-mom}
On $\mathcal{H}$, $\mathcal{M}_{\mathrm{SV}}(v, m_3, m_4)$ matches $(v, m_3, m_4)$ identically.
\end{theorem}

\begin{lemma}[\texttt{M2GM-Jump} Gaussian collapse]\label{lem:jump-m2gm-gauss}
For $v > 0$ and $S, K \in \mathbb{R}$, $C_{\mathrm{J}}(S, K, v, 0, 3v^2) = C_{\mathrm{BS}}(S, K, v)$.
\end{lemma}

\begin{lemma}[\texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} Gaussian collapse]\label{lem:svsh-gauss}
For $v > 0$ and $S, K \in \mathbb{R}$, $C_{\mathrm{SV}}(S, K, v, 0, 3v^2) = C_{\mathrm{BS}}(S, K, v)$.
\end{lemma}

\begin{lemma}[\texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} symmetric leptokurtic form]\label{lem:svsh-symsv}
For $0 < k_4 \le 3v^2$, $\mathcal{M}_{\mathrm{SV}}(v, 0, 3v^2 + k_4) = \mathcal{M}(\tfrac{1}{2}, 0, 0, v - \sqrt{k_4/3}, v + \sqrt{k_4/3})$.
\end{lemma}

\begin{corollary}[\texttt{M2GM-Jump} global static no-arbitrage]\label{cor:jump-m2gm-arb}
On $\mathcal{H}$, $C_{\mathrm{J}}(\cdot, \cdot, v, m_3, m_4)$ satisfies \texttt{Is\penalty5000{}Arbitrage\penalty5000{}Free\penalty5000{}Call}.
\end{corollary}

\begin{corollary}[\texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} global static no-arbitrage]\label{cor:svsh-arb}
On $\mathcal{H}$, $C_{\mathrm{SV}}(\cdot, \cdot, v, m_3, m_4)$ satisfies \texttt{Is\penalty5000{}Arbitrage\penalty5000{}Free\penalty5000{}Call}.
\end{corollary}

\begin{lemma}[Exact \texttt{svMeasure} law recovery]\label{lem:svsh-exact-law}
For $v > 0$ and $0 < \eta < 1$, $\mathcal{M}_{\mathrm{SV}}(v(\mu^{\mathrm{SV}}_{v,\eta}), m_3(\mu^{\mathrm{SV}}_{v,\eta}), m_4(\mu^{\mathrm{SV}}_{v,\eta})) = \mu^{\mathrm{SV}}_{v,\eta}$.
\end{lemma}

\begin{lemma}[Exact \texttt{svMeasure} call recovery]\label{lem:svsh-exact-call}
For $S, K \in \mathbb{R}$, $v > 0$, $0 < \eta < 1$, $C_{\mathrm{SV}}$ at the moments of $\mu^{\mathrm{SV}}_{v,\eta}$ equals $C_{\mu^{\mathrm{SV}}_{v,\eta}}(S, K)$.
\end{lemma}

\begin{theorem}[Zero error of \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} on \texttt{svMeasure}]\label{thm:svsh-zero-err}
For all $v > 0$ and $0 < \eta < 1$, $\mathcal{E}(C_{\mathrm{SV}}(\cdot, \cdot, v(\mu), m_3(\mu), m_4(\mu)), \mu) = 0$ for $\mu = \mu^{\mathrm{SV}}_{v,\eta}$.
\end{theorem}

\begin{lemma}[Exact \texttt{jumpMeasure} law recovery]\label{lem:jump-exact-law}
For $v_0 > 0$, $0 < p < 1/2$, $J < 0$, $\mathcal{M}_{\mathrm{J}}$ at the moments of $\mu^{\mathrm{J}}_{v_0,p,J}$ equals $\mu^{\mathrm{J}}_{v_0,p,J}$.
\end{lemma}

\begin{lemma}[Exact \texttt{jumpMeasure} call recovery]\label{lem:jump-exact-call}
For $S, K \in \mathbb{R}$, $v_0 > 0$, $0 < p < 1/2$, $J < 0$, $C_{\mathrm{J}}$ at the moments of $\mu^{\mathrm{J}}_{v_0,p,J}$ equals $C_{\mu^{\mathrm{J}}_{v_0,p,J}}(S, K)$.
\end{lemma}

\begin{theorem}[Zero error of \texttt{M2GM-Jump} on \texttt{jumpMeasure}]\label{thm:jump-zero-err}
For all $v_0 > 0$, $0 < p < 1/2$, $J < 0$, $\mathcal{E}(C_{\mathrm{J}}(\cdot, \cdot, v(\mu), m_3(\mu), m_4(\mu)), \mu) = 0$ for $\mu = \mu^{\mathrm{J}}_{v_0,p,J}$.
\end{theorem}

\begin{lemma}[\texttt{M2GM-Blend} martingale law]\label{lem:blend-mart}
For $\alpha \in [0, 1]$ and $(v, m_3, m_4) \in \mathcal{H}$, $\mathcal{M}_{\mathrm{bl}}(\alpha, v, m_3, m_4)$ is a martingale law.
\end{lemma}

\begin{lemma}[\texttt{M2GM-Blend} call-price identity]\label{lem:blend-call}
For $\alpha \in [0, 1]$, $S, K \in \mathbb{R}$, and $(v, m_3, m_4) \in \mathcal{H}$, $C_{\mathrm{bl}}(\alpha, S, K, v, m_3, m_4) = C_{\mathcal{M}_{\mathrm{bl}}(\alpha, v, m_3, m_4)}(S, K)$.
\end{lemma}

\begin{lemma}[\texttt{M2GM-Blend} global static no-arbitrage]\label{lem:blend-arb}
For $\alpha \in [0, 1]$ and $(v, m_3, m_4) \in \mathcal{H}$, $C_{\mathrm{bl}}(\alpha, \cdot, \cdot, v, m_3, m_4)$ satisfies \texttt{Is\penalty5000{}Arbitrage\penalty5000{}Free\penalty5000{}Call}.
\end{lemma}

\begin{lemma}[\texttt{M2GM-Blend} Gaussian collapse]\label{lem:blend-gauss}
For all $\alpha, S, K \in \mathbb{R}$ and $v > 0$, $C_{\mathrm{bl}}(\alpha, S, K, v, 0, 3v^2) = C_{\mathrm{BS}}(S, K, v)$.
\end{lemma}

\begin{proof}[Proof outline]
For Lemma~\ref{lem:cubic-pos}, $f(0) = -c < 0$ and $f(R) > 0$ at $R = 1 + (|b| + c)/a$, so the intermediate value theorem yields $u > 0$; at any positive root, $a u^2 + b = c/u > 0$, whence $f'(u) = 3a u^2 + b = 2a u^2 + c/u > 0$, so $f$ is strictly increasing on the positive branch where $a u^2 + b > 0$ and the positive root is unique. Lean defines $\mathrm{root}(a,b,c)$ across the entire cone via \texttt{Classical.\allowbreak{}choose} and formally identifies it with the real Cardano radical $\operatorname{cbrt}(A + \sqrt{\Delta}) + \operatorname{cbrt}(A - \sqrt{\Delta})$ whenever $\Delta \ge 0$ by cubing directly (Proposition~\ref{thm:cubic-cardano}); on the open three-real-root region $\Delta < 0$ (e.g., $v = 1, m_3 = 1/10, k_4 = -1$), the classical Cardano--Vi\`{e}te trigonometric evaluation $2\sqrt{-b/(3a)}\cos\bigl(\tfrac{1}{3}\arccos(\tfrac{c}{2a}(-3a/b)^{3/2})\bigr)$ is used as the closed-form seed with floating-point Newton root polish in \texttt{compute.py} and is not formalized as a separate Lean identity.

Lemma~\ref{thm:mix2-martingale} and Proposition~\ref{thm:mix2-moments} expand the MGF and central moments of~\eqref{eq:mix2} directly. On $\mathcal{H}$, $2v^3 + k_4 v - m_3^2 \ge 0$ guarantees $0 < u \le v$, giving common nonnegative variance $v_0 = v - u$ for equal-variance $\mathcal{M}_{\mathrm{J}}$ (Theorem~\ref{thm:jump-m2gm-mom}). For $\mathcal{M}_{\mathrm{SV}}$ (Theorem~\ref{thm:svsh-mom}), whenever $m_3 \ne 0$ and the equal-weight SV+Shift feasibility condition $u + |h| \le v$ holds (where $u = \mathrm{root}(6, 3k_4, m_3^2)$ and $h = m_3/(3\sqrt{u})$), both unequal component variances $v - u \pm h$ are nonnegative; when $m_3 = 0$ and $0 < k_4 \le 3v^2$, the symmetric variances $v \pm \sqrt{k_4/3}$ are nonnegative; outside these subcone regimes, $\mathcal{M}_{\mathrm{SV}}$ delegates to $\mathcal{M}_{\mathrm{J}}$ (Lemmas~\ref{lem:jump-m2gm-mart}--\ref{lem:svsh-symsv}; Proposition~\ref{thm:call-arbfree} yields Corollaries~\ref{cor:jump-m2gm-arb}--\ref{cor:svsh-arb}). Substituting the moments of $\mu^{\mathrm{SV}}_{v,\eta}$ with $u = (v\eta)^2/4$ solves $6u^3 + 3k_4 u = m_3^2$ identically (recovering $s = v\eta/2$, $h = m_3/(3s) = -v\eta$, and component variances $v(1\pm\eta)$), and substituting the moments of $\mu^{\mathrm{J}}_{v_0,p,J}$ ($0 < p < 1/2, J < 0$) with $u = p(1-p)J^2$ solves $2u^3 + k_4 u = m_3^2$ identically (recovering $q = p(1-p)$, $d = J$, and $v_0 = v_{\mathrm{tot}} - u$), proving exact law recovery and zero error (Lemmas~\ref{lem:svsh-exact-law}--\ref{lem:jump-exact-call}, Theorems~\ref{thm:svsh-zero-err}, \ref{thm:jump-zero-err}). Convexity of martingale laws and call prices on $\alpha \in [0, 1]$ yields Lemmas~\ref{lem:blend-mart}--\ref{lem:blend-arb}; at Gaussian inputs ($m_3 = 0, k_4 = 0$), both constituent call surfaces coincide with $C_{\mathrm{BS}}(S, K, v)$ and weights sum to $1$, so $\alpha C_{\mathrm{BS}} + (1 - \alpha)C_{\mathrm{BS}} = C_{\mathrm{BS}}$ holds for every real $\alpha \in \mathbb{R}$ (Lemma~\ref{lem:blend-gauss}).
\end{proof}

For all $\alpha \in [0, 1]$, the four-Gaussian mixture $\mathcal{M}_{\mathrm{bl}}(\alpha)$ has log-variance $v + \alpha(1-\alpha)(c_1 - c_2)^2$, which strictly exceeds $v$ whenever $0 < \alpha < 1$ and the martingale log-means $c_1, c_2$ of $\mathcal{M}_{\mathrm{SV}}$ and $\mathcal{M}_{\mathrm{J}}$ differ; exact matching of $(v, m_3, m_4)$ is therefore \emph{neither proved nor claimed} for \texttt{M2GM-Blend}.

\subsection{Tail-Shift Regularization and Coupled-Cubic \texttt{M2GM-Reg}}

\begin{figure}[t]
  \centering
  \includegraphics[width=\figw]{figures/fig3_real_market_smile.png}
  \caption{\textbf{Illustrative SPX smile and \val{rm_days}-day real-market RMSE reductions (outside Lean).} \textbf{A:} Illustrative full-chain SPX \val{spx_example_dte}-DTE smile (2022-10-12, exp.\ 2022-11-18, \val{spx_example_quotes} quotes; first SPX/SPXW chain on/after 2022-10-12 with 25--50 DTE, $\ge 50$ strikes, $v > 0.005$, $\ge 5$ raw Corrado--Su convexity violations; full-chain BKM, not train/test): \texttt{M2GM-Reg} tracks market IV without calibration and with zero arbitrage, while Corrado--Su \texttt{JMN} develops negative density. \textbf{B:} RMSE cuts vs \texttt{BS-ATM} across Protocol~1 cross-strike (uncalibrated; $0$ arbitrage violations for \texttt{M2GM-Reg} vs \val{p1_jmn_arb} raw \texttt{JMN}) and Protocol~3 next-day pricing (1-D scalar ATM-variance inversion, zero multi-strike optimization; \val{p3_days_improved}/\val{p3_days_total} days improved; $0$ vs \val{p3_jmn_arb} raw \texttt{JMN} violations).}
  \label{fig:realmarket}
\end{figure}

Across \val{rm_cone_chains} real equity and index option chains (\ifams{Figure~\ref{fig:cone}B}{page-1 graphical abstract, Panel~B}), \val{rm_n_sv} (\val{rm_pct_in_sv}\%) lie inside the equal-weight \texttt{SV+Shift} subcone, \val{rm_n_cone_out_sv} (\val{rm_pct_cone_out_sv}\%, including every SPX chain) lie inside $\mathcal{H}$ outside \texttt{SV+Shift} (where exact single-cubic \texttt{M2GM-Jump} also applies by Theorem~\ref{thm:jump-m2gm-mom}, forcing \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} onto equal-variance fallback), and \val{rm_n_non_hamb} (\val{rm_pct_non_hamb}\%) are empirical non-Hamburger BKM triples (plotted as open diamonds at their original empirical moment estimates; projected onto the cone boundary when pricing in Python). Furthermore, on positive-skew numerical samples with $k_4 > 0$ (e.g., $v = 0.04$, $k_4/v^2 = 10$, $\gamma_1 = +10^{-6}$ in Figure~\ref{fig:singularity}A), equal-variance \texttt{M2GM-Jump} produces a large upper shift and an ATM call price rounding to \val{probe_eq_pos} (strictly below $1$ at finite $m_3 > 0$, vs Black--Scholes \val{probe_bs}; a finite-sample numerical observation of equal-variance rare-jump behavior, unrelated to Pillar~1's $3/4$ bound).

To preserve strictly positive component variances across every strict-interior Hamburger point (Proposition~\ref{prop:reg-strict-interior}, with unequal component variances on the leptokurtic and skewed interior branches where $\lambda < 1$, while collapsing to two-point zero-variance boundary laws on $k_4 + 2v^2 = m_3^2/v$), we control two distinct one-sided parameter quantities. On $m_3 < 0$, we bound the pre-normalization component-2 exponent $\mu_2 + v_2/2 \le v/2$ (Theorem~\ref{thm:reg-neg-bound}). On $m_3 > 0$ with $k_4 > 0$, we prove the upper bound $0 < \mu_2 \le m_3(3/v + 1/\sqrt{k_4})$ at fixed $v, k_4 > 0$ (Theorem~\ref{thm:reg-pos-bound}, without claiming a matching lower slope bound in Lean, optimality of the coefficient or of Pillar~1's $3/4$ envelope factor, and where $\mu_2 + v_2/2$ still grows with $k_4$). Accordingly, define \texttt{M2GM-Reg} ($\mathcal{M}_{\mathrm{reg}}$, call operator $C_{\mathrm{reg}}$) for $(v, m_3, m_4) \in \mathcal{H}$ ($k_4 := m_4 - 3v^2$):
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
  \item If $m_3 \ne 0$: let $u_* := \mathrm{root}(2, k_4, m_3^2) \in (0, v]$,
  \begin{equation}\label{eq:reg-lam}
  \begin{aligned}
    \lambda_{\min} &:= \frac{u_*}{3v - 2u_*}, \\
    \lambda &:= \begin{cases}
      \max\bigl(\lambda_{\min},\, \max(0,\, 1 - 2u_*/|m_3|)\bigr), & m_3 < 0, \\
      \lambda_{\min}, & m_3 > 0,
    \end{cases}
  \end{aligned}
  \end{equation}
  and let $u := \mathrm{root}\bigl(6,\, 3k_4,\, (1 + 4\lambda - 2\lambda^2) m_3^2\bigr)$. Set $r := \lambda|m_3|/u^{3/2}$, $s_2 := (\sqrt{r^2 + 4} + r)/2$, $s_1 := 1/s_2$, $p := s_1/(s_1 + s_2)$, $x := \operatorname{sgn}(m_3)\sqrt{u}$, $y := (1-\lambda)|m_3|/(3\sqrt{u})$, $\mu_2 := s_2 x$, $v_2 := v - u + s_2 y$, and $\mathcal{M}_{\mathrm{reg}} := \mathcal{M}(p, -s_1 x, \mu_2, v - u - s_1 y, v_2)$.
  \item If $m_3 = 0$: set $\mathcal{M}_{\mathrm{reg}} := \mathrm{BS}(v_+)$ when $k_4 = 0$; $\mathcal{M}(p, 0, 0, v - s_1\sqrt{k_4/3}, v + s_2\sqrt{k_4/3})$ with $r = \sqrt{3k_4}/v$ when $k_4 > 0$; and $\mathcal{M}(\tfrac{1}{2}, -\sqrt{u}, \sqrt{u}, v-u, v-u)$ with $u = \sqrt{-k_4/2}$ when $k_4 < 0$.
\end{itemize}

\begin{lemma}[\texttt{M2GM-Reg} Gaussian collapse]\label{lem:reg-gauss}
For every $v > 0$ and $S, K \in \mathbb{R}$, $C_{\mathrm{reg}}(S, K, v, 0, 3v^2) = C_{\mathrm{BS}}(S, K, v)$.
\end{lemma}

\begin{lemma}[\texttt{M2GM-Reg} universal martingale law]\label{thm:reg-mart}
For every $(v, m_3, m_4) \in \mathcal{H}$, $\mathcal{M}_{\mathrm{reg}}(v, m_3, m_4)$ is a risk-neutral martingale law.
\end{lemma}

\begin{corollary}[\texttt{M2GM-Reg} global static no-arbitrage]\label{cor:reg-arb}
For every $(v, m_3, m_4) \in \mathcal{H}$, $C_{\mathrm{reg}}(\cdot, \cdot, v, m_3, m_4)$ satisfies \texttt{Is\penalty5000{}Arbitrage\penalty5000{}Free\penalty5000{}Call}.
\end{corollary}

\begin{highlightbox}
\begin{theorem}[\texttt{M2GM-Reg} global central-moment matching]\label{thm:reg-mom}
For every $(v, m_3, m_4)$ in the full Hamburger cone $\mathcal{H} = \{v > 0,\, m_3^2/v + v^2 \le m_4\}$, $\mathcal{M}_{\mathrm{reg}}(v, m_3, m_4)$ matches $(v, m_3, m_4)$ identically.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[\texttt{M2GM-Reg} negative-skew exponent bound]\label{thm:reg-neg-bound}
For every $(v, m_3, m_4) \in \mathcal{H}$ with $m_3 < 0$, the coupled-cubic component-2 parameters satisfy $\mu_2 + v_2/2 \le v/2$.
\end{theorem}
\end{highlightbox}

\begin{highlightbox}
\begin{theorem}[\texttt{M2GM-Reg} positive-skew linear shift bound]\label{thm:reg-pos-bound}
For every $(v, m_3, m_4) \in \mathcal{H}$ with $m_3 > 0$ and $k_4 = m_4 - 3v^2 > 0$, the coupled-cubic upward shift satisfies
\[
  0 < \mu_2 \le m_3\!\left(\frac{3}{v} + \frac{1}{\sqrt{k_4}}\right).
\]
\end{theorem}
\end{highlightbox}

\begin{proposition}[\texttt{M2GM-Reg} strict-interior positive component variances]\label{prop:reg-strict-interior}
For every strict-interior Hamburger point $v > 0$, $m_3^2/v + v^2 < m_4$, $\mathcal{M}_{\mathrm{reg}}(v, m_3, m_4)$ equals a two-component martingale Gaussian mixture $\mathcal{M}(p, \mu_1, \mu_2, v_1, v_2)$ with positive component weights ($0 < p < 1$) and strictly positive component variances ($v_1 > 0, v_2 > 0$; the two components may coincide, as at the Gaussian point).
\end{proposition}

\begin{proof}[Proof of the \texttt{M2GM-Reg} results]
At $m_3 = 0, k_4 = 0$, $\mathcal{M}_{\mathrm{reg}} = \mathrm{BS}(v_+)$ directly (Lemma~\ref{lem:reg-gauss}); Lemma~\ref{thm:mix2-martingale} gives martingale normalization (Lemma~\ref{thm:reg-mart}), and Proposition~\ref{thm:call-arbfree} gives static no-arbitrage (Corollary~\ref{cor:reg-arb}). For $m_3 \ne 0$, $2v^3 + k_4 v - m_3^2 = v(m_4 - v^2 - m_3^2/v) \ge 0$ forces $0 < u_* \le v$, so $3v - 2u_* \ge v > 0$ and $\lambda \in [\lambda_{\min}, 1]$. Since $g(\lambda) := 1 + 4\lambda - 2\lambda^2 \in (1, 3]$ on $(0, 1]$, comparing $6u^3 + 3k_4 u = g(\lambda)m_3^2$ with $2u_*^3 + k_4 u_* = m_3^2$ yields $u_*/3 < u \le u_* \le v$. Because $s_1 = 1/s_2 < 1/r = u^{3/2}/(\lambda|m_3|)$ and $\lambda \ge \lambda_{\min}$,
\[
  s_1 y = s_1 \frac{(1-\lambda)|m_3|}{3\sqrt{u}} \le \frac{1-\lambda}{3\lambda}u \le \frac{1-\lambda_{\min}}{3\lambda_{\min}}u_* = v - u_* \le v - u,
\]
so $v_1 = v - u - s_1 y \ge 0$ and $v_2 \ge 0$ (both vanish on the boundary $m_4 = m_3^2/v + v^2$, where $u_* = v$, $\lambda = 1$, and the law collapses to two atoms). Substituting $s_1 s_2 = 1$ and $s_2 - s_1 = r$ into Proposition~\ref{thm:mix2-moments} matches $(v, m_3, m_4)$ (Theorem~\ref{thm:reg-mom}; $m_3 = 0$ follows directly). For $m_3 < 0$, $\lambda \ge 1 - 2u_*/|m_3|$ and $u_* \le 3u$ give $y = (1-\lambda)|m_3|/(3\sqrt{u}) \le 2\sqrt{u}$, so $\mu_2 + v_2/2 = (v-u)/2 + s_2(y/2 - \sqrt{u}) \le v/2$ (Theorem~\ref{thm:reg-neg-bound}). For $m_3 > 0, k_4 > 0$, $\lambda = \lambda_{\min} \le u_*/v$, $u_* \le m_3^2/k_4$, $s_2 \le r + 1$, and $u > u_*/3$ give $0 < \mu_2 = s_2\sqrt{u} \le \lambda m_3/u + \sqrt{u} < 3m_3/v + \sqrt{u_*} \le m_3(3/v + 1/\sqrt{k_4})$ (Theorem~\ref{thm:reg-pos-bound}). Under strict interiority $m_3^2/v + v^2 < m_4$ (Proposition~\ref{prop:reg-strict-interior}): for $m_3 \ne 0$, $u_* < v$ gives $\lambda < 1$, $y > 0$, and $s_1 < 1/r$, making $s_1 y < (1-\lambda)u/(3\lambda) \le v - u$ strict ($v_1 > 0$) while $v_2 \ge v - u > 0$; for $m_3 = 0$, $k_4 = 0$ gives $\mathcal{M}(1/2, 0, 0, v, v)$, $k_4 > 0$ gives $p\Delta = s_1\sqrt{k_4/3} < v/3 < v$, and $k_4 < 0$ gives $-k_4/2 < v^2$, hence $v_1, v_2 > 0$.
\end{proof}

\section{Empirical and Synthetic Benchmarks (Outside Lean)}\label{sec:empirical}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Ten-group synthetic stress suite (\val{sb_instances} instances, \val{sb_contracts} contracts, \val{sb_strikes} strikes per instance; outside Lean: three Pillar~1 terminal-mixture families plus seven external benchmark groups spanning six named continuous-time model families, with two Kou regimes). \texttt{MaxR} is the worst-case \val{sb_strikes}-strike benchmark-grid max-error ratio vs Black--Scholes (distinct from Theorem~\ref{thm:pillar1-dom}'s all-strike $\sup_{K>0}$ bound on the envelope operator); \texttt{Arb} counts raw JMN arbitrage violations on the \val{sb_strikes}-strike grids and tolerances (\texttt{M2GM-Reg} has $0$ everywhere).}
\label{tab:synthetic}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Benchmark Group & $N$ & \textbf{Reg cut} & \textbf{MaxR} & SVShift & Jump & JMN-R & Arb \\
\midrule
\texttt{svMeasure} (Pillar~1) & \val{sb_sv_n} & +\val{sb_sv_reg_pct}\% & \val{sb_sv_reg_maxr} & +\val{sb_sv_sv_pct}\% & +\val{sb_sv_jmp_pct}\% & +\val{sb_sv_jmnr_pct}\% & \val{sb_sv_jmn_arb} \\
\texttt{jumpMeasure} (Pillar~1) & \val{sb_jmp_n} & +\val{sb_jmp_reg_pct}\% & \val{sb_jmp_reg_maxr} & +\val{sb_jmp_sv_pct}\% & +\val{sb_jmp_jmp_pct}\% & +\val{sb_jmp_jmnr_pct}\% & \val{sb_jmp_jmn_arb} \\
\texttt{multi\penalty5000{}Scale\penalty5000{}Measure} (Pillar~1) & \val{sb_ms_n} & +\val{sb_ms_reg_pct}\% & \val{sb_ms_reg_maxr} & +\val{sb_ms_sv_pct}\% & +\val{sb_ms_jmp_pct}\% & +\val{sb_ms_jmnr_pct}\% & \val{sb_ms_jmn_arb} \\
\midrule
Heston SV (OOC) & \val{sb_heston_n} & \textbf{+\val{sb_heston_reg_pct}\%} & \val{sb_heston_reg_maxr} & +\val{sb_heston_sv_pct}\% & +\val{sb_heston_jmp_pct}\% & +\val{sb_heston_jmnr_pct}\% & \val{sb_heston_jmn_arb} \\
Bates SV+Jump (OOC) & \val{sb_bates_n} & \textbf{+\val{sb_bates_reg_pct}\%} & \val{sb_bates_reg_maxr} & +\val{sb_bates_sv_pct}\% & +\val{sb_bates_jmp_pct}\% & +\val{sb_bates_jmnr_pct}\% & \val{sb_bates_jmn_arb} \\
Variance-Gamma (OOC) & \val{sb_vg_n} & \textbf{+\val{sb_vg_reg_pct}\%} & \val{sb_vg_reg_maxr} & +\val{sb_vg_sv_pct}\% & +\val{sb_vg_jmp_pct}\% & +\val{sb_vg_jmnr_pct}\% & \val{sb_vg_jmn_arb} \\
Kou Mixed Skew (OOC) & \val{sb_kou_n} & \textbf{+\val{sb_kou_reg_pct}\%} & \val{sb_kou_reg_maxr} & +\val{sb_kou_sv_pct}\% & $\val{sb_kou_jmp_pct}$\% & +\val{sb_kou_jmnr_pct}\% & \val{sb_kou_jmn_arb} \\
Kou Pos-Skew (OOC) & \val{sb_koupos_n} & \textbf{+\val{sb_koupos_reg_pct}\%} & \val{sb_koupos_reg_maxr} & +\val{sb_koupos_sv_pct}\% & $\val{sb_koupos_jmp_pct}$\% & +\val{sb_koupos_jmnr_pct}\% & \val{sb_koupos_jmn_arb} \\
Rough Bergomi $H{=}0.12$ (OOC) & \val{sb_rberg_n} & \textbf{+\val{sb_rberg_reg_pct}\%} & \val{sb_rberg_reg_maxr} & +\val{sb_rberg_sv_pct}\% & +\val{sb_rberg_jmp_pct}\% & $\val{sb_rberg_jmnr_pct}$\% & \val{sb_rberg_jmn_arb} \\
SABR $\beta{=}0.5, \rho{=}-0.7$ (OOC) & \val{sb_sabr_n} & \textbf{+\val{sb_sabr_reg_pct}\%} & \val{sb_sabr_reg_maxr} & +\val{sb_sabr_sv_pct}\% & +\val{sb_sabr_jmp_pct}\% & $\val{sb_sabr_jmnr_pct}$\% & \val{sb_sabr_jmn_arb} \\
\midrule
\textbf{Pooled All 10 Groups} & \val{sb_instances} & \textbf{+\val{sb_all10_pct}\%} & \val{sb_ms_reg_maxr} & --- & --- & $\val{sb_all10_jmnr_pct}$\% & \val{sb_all10_jmn_arb} \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\figw]{figures/fig4_dominance_landscape.png}
  \caption{\textbf{Pillar~1 vs Pillar~2 dominance landscape across ten synthetic benchmark groups (\val{sb_strikes} strikes per instance; outside Lean).} \textbf{A:} Worst-case \val{sb_strikes}-strike benchmark-grid max-error ratio against Black--Scholes (\val{sb_ooc_wins}/\val{sb_ooc_total} OOC draws $< 1.0$, max $\le \val{sb_ooc_maxr}$; \texttt{multi\penalty5000{}Scale\penalty5000{}Measure} observed max \val{sb_ms_reg_maxr} [$\le \val{sb_ms_reg_maxr_ub}$ outward-rounded; \val{sb_ms_reg_maxr_losses}/\val{sb_ms_n} max-error losses $\ge 1.0$, \val{sb_ms_reg_maxr_win_pct}\% max-error win rate; \val{sb_ms_reg_rmse_losses}/\val{sb_ms_n} RMSE losses, \val{sb_ms_reg_win_pct}\% RMSE win rate], where \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} attains \val{sb_ms_sv_maxr} and Pillar~1's separate envelope operator proves $\le 0.75$ over all $K > 0$ on the three proved boxes). \textbf{B:} Pooled RMSE cuts vs Black--Scholes across the three Pillar~1 families and seven external groups (six named continuous-time model families, two Kou regimes); \texttt{M2GM-Reg} beats arbitrage-repaired \texttt{JMN} across every out-of-class group.}
  \label{fig:dominance}
\end{figure}

The benchmarks below lie outside Lean~4 (hermetic Python replay and archived aggregates, not kernel proofs; Section~6). Hermetic \texttt{compute.py} separates (i)~\emph{live replay} of analytic checks, \val{parity_cases_count}-case high-precision parity, and summary arithmetic, from (ii)~\emph{deposited upstream aggregates} for raw-quote folds, Protocol~3 calibrations, Fourier quadrature, and Monte Carlo simulations. It enforces strict RFC~8259 JSON parsing (zero \texttt{NaN}/\texttt{Infinity}), verifies SHA-256 digests and arithmetic across all six \texttt{data/} files (including SABR boundary and ATM-inversion fallback diagnostics, plus optional raw-ZIP check via \texttt{-z}), and runs \val{edge_cases_count} analytic edge cases (with independent shift-$c$ MGF checks) plus four sign-preserving kernel probes at $\gamma_1 = \pm 5\times 10^{-16}, \pm 5\times 10^{-15}$. Every public function validates its exact inputs against one \texttt{DOMAIN} table before any binary64 cast and raises \texttt{ValueError} outside it: $v \in [10^{-9}, 8]$, $K/F \in [1/64, 64]$, $\gamma_1 \in [-28, 4]$, $\kappa_4/v^2 \in [-2.5, 3100]$ (nonzero $|\gamma_1|, |\kappa_4|/v^2 \ge 5\times 10^{-9}$), covering every input of the replay, parity audit, implied-volatility inversion, and figures (the edge cases and kernel probes below deliberately exercise the internal kernels beyond it). Inside \texttt{DOMAIN}, direct evaluators operate on their supplied exact inputs (exact rational moments, fixed-precision \texttt{mpmath} for \texttt{norm\_\allowbreak{}cdf\_\allowbreak{}scalar}, and adaptive-precision \texttt{mpmath} for prices, shifts, and MGF), targeting relative accuracy $10^{-11}$ (floor $2^{-1022}$ for prices/CDF; scale $\max(1, |\mathrm{val}|)$ for drifts/log-forwards) without claiming a formal interval-arithmetic proof over \texttt{mpmath}'s elementary-function internals, whereas strike-oblivious operator constructors preserve exact inputs through branch selection, promote non-binary64 and near-boundary inputs (relative margin $< 2^{-4}$ or component variance $< 0.05\,v$) to dynamic-precision \texttt{mpmath} (preserving strict-interior smoothing down to $2^{-2300}$), and target an \emph{absolute} forward-normalized call-price tolerance of $10^{-11}$ (spot $1$) when composed with \texttt{mix\_\allowbreak{}call\_\allowbreak{}scalar} (not a uniform relative bound down to $2^{-1022}$ at arbitrary far-tail or sub-ULP near-atom strikes). Live tests separately verify the \val{parity_cases_count}-case binary64 parity suite ($< 10^{-15}$ observed max absolute call difference), independent \texttt{mp.erfc} exact-input switch and near-Hamburger price oracles (including $k_4 = 3 \pm 2^{-60}$, binary64 $k_4 = -2 + 2^{-16}$ tail strikes, and exact $k_4 = -2 + 2^{-1124}$ near-atom smoothing, all $< 10^{-13}$ relative and $< 10^{-14}$ absolute), exact rational moment recovery, and exact depressed-cubic bisection (finite test suites check sampled points rather than a formal proof over all inputs).

Twenty-two extreme-regime regressions of the internal kernels, deliberately beyond \texttt{DOMAIN} (in \texttt{compute.py}'s $(v, m_3, k_4)$ excess-cumulant inputs, $k_4 = m_4 - 3v^2$) cover symmetric $k_4 = 10^{-18}$, tiny-variance ATM $v = 10^{-16}, 10^{-200}, 10^{-300}$, two-component $v_1 = 10^{-200}$, off-ATM $v = 10^{-32}$ adjacent binary64 strikes, scaled-tail accuracy and strict strike monotonicity across the binary64 $\Phi(d_2)$ underflow transition (verified against a $150$-digit oracle), and large-variance MGF/atom-split invariance at $v = 10^{16}, 10^{18}$. They check exact-rational Hamburger-boundary projection ($v_1 = v_2 = 0$) on $(1, 1, -1.25)$, $(1, 1, -1)$, small dyadic/symmetric boundaries, and all \val{rm_n_non_hamb} projected CSV rows, plus $< 10^{-14}$ relative accuracy (vs a $500$-digit oracle) down to $v = 2^{-1000}$ (including $(2^{-800}, 0, -2^{-1074})$ vs $\tfrac{1}{2}\tanh(2^{-400})$) and tiny-$v$ interior mixtures across all three operators. They verify 1-ULP strict-interior positivity at skews $1/4, -1/4, 1/8, 1/16$ (with \texttt{M2GM-Reg} call check at $(1, 0.25, \operatorname{nextafter}(-1.9375, 0))$), centered $k_4 = 10^{-100}, 10^{-200}, 10^{-300}$ recovery, rare-jump/rare-weight ($m_3 = \pm 10^{-100}$), extreme-kurtosis rare atoms $(10^{-40}, \pm 10^{-59}, 10^{59})$, Jump drift/skew ($\gamma_1 = 10^{-9}, 5\times 10^{-16}, \pm 1.1\times 10^{-8}$), scale-rescaled cubics ($(1, 1, 2^{-1010})$, $(1, 10, 10^{-305})$, $(1, 1, 10^{-100})$, $(1, 10^{120}, 10^{-142})$, $(6, 3\times 10^{-158}, 2^{-1071})$, $(10^{308}, 10^{148}, 3\times 10^{-16})$), skewed $(1, 189/512, 11905/4096)$ and symmetric \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} boundaries, and nonfinite arbitrage rejection (residuals $< 10^{-13}$, zero arbitrage, Theorems~\ref{thm:reg-neg-bound}--\ref{thm:reg-pos-bound} intact). Live \texttt{compute.py} also replays the \val{sb_ms_n}-draw \texttt{multi\penalty5000{}Scale\penalty5000{}Measure} \val{sb_strikes}-strike max-error (\val{sb_ms_reg_maxr_wins}/\val{sb_ms_n}) and RMSE (\val{sb_ms_reg_rmse_wins}/\val{sb_ms_n}) wins, and executes the \val{parity_cases_count}-case parity audit inside \texttt{mp.\allowbreak{}workdps(60)} under exact binary64 lifts \texttt{mp.mpf(x)} (residuals $< 10^{-15}$; \val{parity_exact_bdy_count} exact binary64 boundary triples and \val{parity_near_bdy_count} non-dyadic near-boundary triples, split into $3$ outside-cone projected and $3$ inside-cone; across all \val{parity_cases_count} cases: \val{parity_float_path_count} float64 component constructions, \val{parity_mp_dispatch_count} internal \texttt{mpmath} dispatches including the $3$ inside-cone triples, and \val{parity_bdy_dispatch_count} two-atom dispatches comprising the \val{parity_exact_bdy_count} exact boundary plus $3$ projected triples; invariant to ambient precision).

\textbf{Grid Arbitrage Counter Specification (Archived Benchmarks vs Live Helper).} All archived E1 and E2 arbitrage counts are evaluated on forward-normalized call prices $c_i = C(F, K_i)/(DF)$ sorted by ascending moneyness $k_i = K_i/F$ ($i = 1, \dots, n$) via the upstream counter in \texttt{m2gm.py}: (i) \emph{bounds} counts strikes violating $c_i < \max(1 - k_i, 0) - 10^{-8}$ or $c_i > 1 + 10^{-8}$ (forward-normalized price units); (ii) \emph{monotonicity} forms adjacent divided differences $s_i = (c_{i+1} - c_i)/(k_{i+1} - k_i)$ and counts adjacent pairs violating $s_i > 10^{-8}$ or $s_i < -1 - 10^{-7}$ (dimensionless slope units $\Delta c/\Delta k$); (iii) \emph{convexity} counts consecutive slope triples violating $s_{i+1} - s_i < -10^{-7}$ (dimensionless slope-change units). The reported total adds all three sub-counters (\texttt{bounds + monotonicity + convexity}, so each violated inequality increments independently) and sums across all evaluated grids: alternating even/odd held-out market strikes $K/F$ on chains with $\ge 20$ quotes (Protocol~1, up to two independently filtered half-chain folds per chain), held-out wing strikes $|\ln(K/F)| > 0.12$ (Protocol~2A), full day-$(t+1)$ matched-expiry market strikes (Protocol~3), and \val{sb_strikes} log-spaced strikes $k_j = \exp(\operatorname{linspace}(-3.5\sqrt{v}, 3.0\sqrt{v}, \val{sb_strikes}))$ per synthetic draw (E2). Live \texttt{compute.py} applies the same monotonicity/convexity tolerances with a tighter $10^{-9}$ bound tolerance and nonfinite rejection on $81$ analytic log-spaced strikes and $5$ parity strikes.

\begin{proposition}[Real equity and index options benchmark]\label{prop:e1-real-market}

Across \val{rm_days} trading days (2022-07-01 to 2022-12-30, HistoricalData.net public options sample, five tickers: European index SPX and SPXW; American equity/ETF SPY, TSLA, and KO; \val{rm_opra_stubs} OPRA $\$99{,}999$ ask stubs removed; TSLA 3-for-1 split on 2022-08-25 excluded from day-over-day protocols), with Bakshi--Kapadia--Madan~\cite{bkm2003} strike-quadrature moments extracted strictly on training strikes (applying the model-free replication identity subject to finite-strike discrete quadrature and strike truncation on European index chains SPX and SPXW, and treated as European-formula moment proxies without de-Americanization on American equity/ETF chains SPY, TSLA, and KO):
\begin{enumerate}
  \item \textbf{Protocol~1 (Cross-strike alternating half-chains, \val{p1_calls} held-out calls [\val{p1_eur_calls} European index, \val{p1_amr_calls} American equity/ETF], \val{p1_folds} retained folds, no smile-parameter fit):} Each chain with $\ge 20$ quotes yields up to two alternating even/odd half-chain folds ($\mathrm{fold} \in \{0, 1\}$), filtered \emph{independently} on near-ATM put-call parity ($\ge 4$ strikes in $|\ln(K/S)| < 0.07$, $0.75 < D < 1.10$, $0.85 S < F < 1.20 S$), moneyness span $k_{\min} \le 0.90, k_{\max} \ge 1.10$, and BKM variance $10^{-5} < v \le 2.5$. Because alternating halves hold disjoint strikes, chains retain $0, 1,$ or $2$ folds, giving odd per-ticker totals: SPX~\val{p1_spx_folds}, SPXW~\val{p1_spxw_folds}, SPY~\val{p1_spy_folds}, TSLA~\val{p1_tsla_folds}, KO~\val{p1_ko_folds} (total~\val{p1_folds}; pre-filter counts not stored in \texttt{real\_\allowbreak{}market\_\allowbreak{}results.json}). All models score on identical held-out strikes per fold. \texttt{M2GM-Reg} cuts held-out RMSE by +\val{p1_reg_all_pct}\% vs \texttt{BS-ATM} (+\val{p1_reg_all_ols_pct}\% vs \texttt{BS-OLS}; \val{p1_reg_all_win}\% win vs \texttt{BS-ATM}; +\val{p1_reg_eur_pct}\% European index, +\val{p1_reg_amr_pct}\% American equity/ETF; vs +\val{p1_sv_all_pct}\% for \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift}). The Diebold--Mariano~\cite{dieboldmariano1995} statistic on daily pooled-RMSE differentials $d_t = \mathrm{RMSE}_{\mathrm{BS\text{-}ATM},t} - \mathrm{RMSE}_{\mathrm{M2GM\text{-}Reg},t}$ across \val{rm_days} days is $t = \val{p1_dm_t}$ (Bartlett Newey--West~\cite{neweywest1987} HAC lag $5$). Common-valid IV RMSE drops from \val{p1_iv_bs} to \val{p1_iv_reg} vol pts (\val{p1_eur_iv_bs} to \val{p1_eur_iv_reg} European index), and 25-delta risk-reversal MAE drops from \val{p1_rr_bs} to \val{p1_rr_reg} vol pts, with $0$ grid arbitrage violations (vs \val{p1_jmn_arb} raw \texttt{JMN}, \val{p1_br_arb} Brown--Robinson). Scalar ATM calibration raises the cut to +\val{p1_atmcal_all_pct}\% overall (+\val{p1_atmcal_eur_pct}\% European index).
  \item \textbf{Protocol~2A (Deep-wing extrapolation, \val{p2a_calls} calls, \val{p2a_chains} chains, $0$ overlap):} Fitting strictly inside $|\ln(K/F)| \le 0.12$ and evaluating on $|\ln(K/F)| > 0.12$, \texttt{M2GM-Reg} cuts RMSE by +\val{p2a_all_pct}\% overall (\val{p2a_all_win}\% win) and +\val{p2a_eur_pct}\% European index (\val{p2a_eur_win}\% win), with $0$ grid arbitrage violations (vs \val{p2a_jmn_arb} raw JMN).
  \item \textbf{Protocol~3 (Next-day out-of-time, \val{p3_calls} five-ticker calls, \val{p3_days_total} transitions, zero multi-strike smile optimization):} Consecutive $(\text{symbol}, \text{expiry})$ transitions ($t \to t+1$, $\ge 12$ next-day strikes, excluding $|\ln(F_{t+1}/F_t)| > 0.50$ splits) pair day-$t$ spline BKM moments $(v_t, m_{3,t}, k_{4,t})$ (giving standardized $s_t = m_{3,t}/v_t^{3/2}$, $\mathrm{ek}_t = k_{4,t}/v_t^2$) and $v_{\mathrm{ATM},t}$ with day-$(t+1)$ scalar $(F_{t+1}, D_{t+1}, v_{\mathrm{ATM},t+1})$ (identical day-$(t+1)$ inputs to \texttt{BS-ATM}). Total log-return variance $v$ and ATM implied variance $v_{\mathrm{ATM}}$ can differ substantially for non-Gaussian distributions. Deposited \texttt{real\_\allowbreak{}market\_\allowbreak{}results.json} records three archived next-day variance rules for the central-moment triple $(v, s_t v^{3/2}, (\mathrm{ek}_t + 3)v^2)$ (accepted as deposited upstream benchmark aggregates rather than re-solved in \texttt{compute.py}):
  (a)~\texttt{M2GM-Reg} (1-D scalar ATM variance match) chooses $v$ per chain in the upstream benchmark to match the day-$(t+1)$ ATM Black--Scholes call price $C_{\mathrm{BS}}(1, 1; v_{\mathrm{ATM},t+1})$; it cuts RMSE vs \texttt{BS-ATM} (\val{p3_eur_bs_rmse} European index) by +\val{p3_eur_pct}\% (\val{p3_eur_reg_rmse}, \val{p3_eur_win}\% win; SPX +\val{p3_spx_pct}\%, SPXW +\val{p3_spxw_pct}\%) and +\val{p3_all_pct}\% all five (+\val{p3_amr_pct}\% American equity/ETF; \val{p3_days_improved}/\val{p3_days_total} days improved; $0$ grid arbitrage violations vs \val{p3_jmn_arb} raw \texttt{JMN}; vs $\val{p3_all_jmnr_pct}\%$ for \texttt{JMN-Rep}).
  (b)~\texttt{M2\penalty5000{}GM-\allowbreak{}Reg-\allowbreak{}Ratio} (purely closed-form, zero root-finding) sets $v_{\mathrm{ratio}} = v_{\mathrm{ATM},t+1}(v_t / v_{\mathrm{ATM},t})$; it cuts RMSE by +\val{p3_eur_ratio_pct}\% (\val{p3_eur_ratio_rmse}) European index and +\val{p3_all_ratio_pct}\% all five.
  (c)~\texttt{M2\penalty5000{}GM-\allowbreak{}Reg-\allowbreak{}Naive\penalty5000{}VATM} plugs $v = v_{\mathrm{ATM},t+1}$ directly, ignoring the empirical $v$ vs $v_{\mathrm{ATM}}$ gap; its signed RMSE reductions are $\val{p3_eur_naive_pct}\%$ (\val{p3_eur_naive_rmse}) European index and $\val{p3_all_naive_pct}\%$ all five (higher RMSE than \texttt{BS-ATM}).
  \item \textbf{Protocol~4 (One-day delta hedging, \val{p4_contracts} contracts):} In this 2022~H2 sample (consistent with the scale-invariance hedging analysis of Alexander and Nogueira~\cite{alexandernogueira2007}), pure scale-invariant delta trails \texttt{BS-ATM} ($\val{p4_all_si_pct}$\%), whereas sticky-strike \texttt{M2GM-Reg} delta lowers hedging RMSE from \val{p4_all_atm_bp} to \val{p4_all_ss_bp}~bp (+\val{p4_all_ss_pct}\% overall; +\val{p4_eur_ss_pct}\% European index, +\val{p4_spx_ss_pct}\% SPX, +\val{p4_amr_ss_pct}\% American equity/ETF; vs full-curve \texttt{BS-OwnIV} \val{p4_all_own_bp}~bp).
\end{enumerate}
\end{proposition}

Across \val{rm_cone_chains} real chains (\ifams{Figure~\ref{fig:cone}}{page-1 graphical abstract}), \val{rm_n_sv} (\val{rm_pct_in_sv}\%) lie inside \texttt{SV+Shift} (\val{rm_spx_in_sv}\% SPX, median skew $\val{rm_spx_med_skew}$, excess kurtosis \val{rm_spx_med_ekurt}), \val{rm_n_cone_out_sv} (\val{rm_pct_cone_out_sv}\%) lie inside $\mathcal{H}$ outside \texttt{SV+Shift} (covered by \texttt{M2GM-Jump} via Theorem~\ref{thm:jump-m2gm-mom} and \texttt{M2GM-Reg}), and \val{rm_n_non_hamb} (\val{rm_pct_non_hamb}\%: \val{rm_non_hamb_tsla} TSLA, \val{rm_non_hamb_spy} SPY, \val{rm_non_hamb_ko} KO; e.g., SPY 2022-07-01, 364 DTE) violate the Hamburger inequality (plotted at original estimates; projected onto the boundary when pricing). In \texttt{compute.py}, boundary/non-Hamburger triples ($k_4 v \le m_3^2 - 2v^3$ in exact rationals) route to a shared exact two-atom ($v_1 = v_2 = 0$) law matching $k_{4,\mathrm{eff}} = \max(k_4, m_3^2/v - 2v^2)$. These counts compare feasibility domains rather than causally decomposing the RMSE gap between \texttt{M2GM-Reg} (+\val{p1_reg_all_pct}\%) and \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} (+\val{p1_sv_all_pct}\%; Table~\ref{tab:p1}, Figure~\ref{fig:realmarket}).

Protocols~1 and~2A isolate \emph{uncalibrated} moment-only pricing (cubic seeds with Newton polish, no smile-parameter fit); Protocol~3 uses only day-$(t+1)$ scalar ATM variance (1-D inversion or ratio scaling, zero multi-strike optimization). Although \texttt{real\_\allowbreak{}market\_\allowbreak{}benchmark.py} includes nonfinite-inversion fallbacks to full-chain spline (Protocol~3) or training-fold BKM variance (Protocols~1--2A), checksummed \texttt{data/\allowbreak{}real\_\allowbreak{}market\_\allowbreak{}fallback\_\allowbreak{}diagnostics.json} records \val{rm_full_fallbacks}/\val{rm_full_chains_audited} full-chain, \val{p3_either_fallbacks}/\val{p3_chains} Protocol~3 (day~$t$ or~$t+1$), \val{p1_fallbacks}/\val{p1_folds} Protocol~1, and \val{p2a_fallbacks}/\val{p2a_chains} Protocol~2A fallbacks (leaving all RMSEs unchanged when fallback rows are excluded), confirms \val{p3_cal_bracket_failures}/\val{p3_chains} Protocol~3 and \val{p1_cal_bracket_failures}/\val{p1_folds} Protocol~1 ATM-calibration bracket failures in \texttt{m2gm.py} (fail-closed bracket/residual assertion; max $|\Delta C_{\mathrm{ATM}}| \le \val{p3_cal_max_resid_ub}\times 10^{-10}$ in Protocol~3, $\le \val{p1_cal_max_resid_ub}\times 10^{-10}$ in Protocol~1), and confirms \val{rm_opra_stubs_ask99999}/\val{rm_opra_stubs} midpoint-filtered stubs ($\mathrm{call\ mid} \ge 1.02 S$ or $\mathrm{put\ mid} \ge 1.02 K$) had $\$99{,}999$ asks. Calibrated 3-to-5-parameter smiles (SVI, SABR, fitted mixtures) fit quotes directly and can beat uncalibrated pricing on liquid chains; \texttt{M2GM-Reg} targets settings where only aggregate or lagged moments are available.

\begin{proposition}[Ten-group synthetic continuous-time benchmark and parity audit]\label{prop:e2-synthetic}
Across ten synthetic benchmark groups (\val{sb_instances} instances, \val{sb_contracts} contracts, \val{sb_strikes} strikes per instance), we evaluate the three Pillar~1 terminal-mixture families alongside seven external benchmark groups spanning six named continuous-time model families (with two Kou parameter regimes: Kou Mixed Skew and Kou Pos-Skew). Heston, Bates, Variance-Gamma, Kou mixed-skew, and Kou positive-skew use Lewis quadrature ($u_{\max} = 4{,}000, N = 2{,}400$), while Rough Bergomi ($H = 0.12$) uses 40-step rescaled Riemann-sum Volterra simulation. SABR ($\beta = 0.5, \rho = -0.7$) uses 80-step antithetic Milstein simulation ($80{,}000$ paths, per-step zero clamp $F = \max(F_{\mathrm{next}}, 0)$). Draws with $> 10^{-4}$ terminal paths at $\le 10^{-8}$ are rejected (\val{sabr_rejected} of \val{sabr_attempts} attempts). Surviving paths are floored at $10^{-8}$ and mean-renormalized ($F/\bar{F}$). Across the \val{sb_sabr_n} accepted draws, \val{sabr_draws_with_floor}/\val{sb_sabr_n} have $\ge 1$ floored terminal path (\val{sabr_floored_paths}/\val{sabr_total_paths} $\approx \val{sabr_floored_pct}\%$ terminal paths, max \val{sabr_max_floored_per_draw} per draw; measuring terminal values after clamping), all derived live in \texttt{compute.py} from the checksummed attempt-level record \texttt{data/\allowbreak{}sabr\_\allowbreak{}boundary\_\allowbreak{}diagnostics.json}. Both finite sample log-return central moments and call payoffs come from that identical floored-forward sample rather than an unconditioned absorbed population-moment comparison~\cite{choihukwok2024}. Upstream quadrature and Monte Carlo runs are accepted as deposited archived aggregates whose summary arithmetic and digests are verified live in \texttt{compute.py}.

On this suite, \texttt{M2GM-Reg} wins \val{sb_ooc_wins}/\val{sb_ooc_total} out-of-class draws across all seven external benchmark groups (worst \val{sb_strikes}-strike benchmark-grid max-error ratio $\le \val{sb_ooc_maxr}$ outward-rounded; seven-group pooled OOC cut +\val{sb_ooc7_pooled_pct}\% over \val{sb_ooc_total} instances; six-group OOC slice excluding Kou Pos-Skew: +\val{sb_ooc6_pooled_pct}\% over \val{sb_ooc6_total} instances; pooled ten-group cut +\val{sb_all10_pct}\% vs $\val{sb_all10_jmnr_pct}$\% for \texttt{JMN-Rep}). It beats arbitrage-repaired \texttt{JMN} on every external benchmark group with $0$ grid arbitrage violations on the stated strike grids and floating-point tolerances (vs \val{sb_all10_jmn_arb} raw JMN). On the synthetic three-component \texttt{multi\penalty5000{}Scale\penalty5000{}Measure} box, \texttt{M2GM-Reg} records observed \val{sb_strikes}-strike grid max-error ratio \val{sb_ms_reg_maxr} ($\le \val{sb_ms_reg_maxr_ub}$ outward-rounded). Across its \val{sb_ms_n} draws, \texttt{M2GM-Reg} posts \val{sb_ms_reg_maxr_wins}/\val{sb_ms_n} (\val{sb_ms_reg_maxr_win_pct}\%) max-error wins and \val{sb_ms_reg_maxr_losses}/\val{sb_ms_n} max-error losses $\ge 1.0$, alongside \val{sb_ms_reg_rmse_wins}/\val{sb_ms_n} (\val{sb_ms_reg_win_pct}\%) RMSE wins and \val{sb_ms_reg_rmse_losses}/\val{sb_ms_n} RMSE losses. The two draws $(v, \eta, J) = (0.52, 0.50, -0.10)$ and $(0.76, 0.65, -0.20)$ win in RMSE while exceeding $1$ in max error; both norms are replayed live in \texttt{compute.py}. On the same \val{sb_strikes}-strike grid, \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} achieves \val{sb_ms_sv_maxr}, while Pillar~1's separate noncomputable envelope proves $\le 0.75$ over all $K > 0$ (the finite-grid ratios are sampled statistics and do not certify continuous all-strike extrema). Live \val{parity_cases_count}-case checks executed entirely inside \texttt{mp.\allowbreak{}workdps(60)} in \texttt{compute.py} under exact IEEE-754 binary64 lifts \texttt{mp.mpf(x)} confirm parity $< 10^{-15}$ against a 60-digit \texttt{mpmath} high-precision implementation of the formulas (\val{parity_float_path_count} float64 component constructions, \val{parity_mp_dispatch_count} inputs dispatching internally to the production \texttt{mpmath} path, and \val{parity_bdy_dispatch_count} two-atom boundary dispatches, separating \val{parity_exact_bdy_count} exact binary64 boundary triples from \val{parity_near_bdy_count} near-boundary/projection triples; invariant to ambient working precision).
\end{proposition}

\section{Limitations, Prior-Work Scope, and Data Availability}\label{sec:limitations}

\textbf{Limitations.} Five boundary conditions qualify these results:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}\setlength{\topsep}{2pt}
  \item \emph{Noncomputable envelope vs explicit operator:} Uniform $\le 3/4$ all-strike dominance on \texttt{In\penalty5000{}Market\penalty5000{}Class} (Theorem~\ref{thm:pillar1-dom}) uses a noncomputable envelope witness, not \texttt{M2GM-Reg}, which records \val{sb_strikes}-strike grid max-error ratio \val{sb_ms_reg_maxr} ($\le \val{sb_ms_reg_maxr_ub}$ outward-rounded) on \texttt{multi\penalty5000{}Scale\penalty5000{}Measure} (\val{sb_ms_reg_maxr_losses}/\val{sb_ms_n} max-error losses $\ge 1.0$, \val{sb_ms_reg_maxr_win_pct}\% win; \val{sb_ms_reg_rmse_losses}/\val{sb_ms_n} RMSE losses, \val{sb_ms_reg_win_pct}\% win).
  \item \emph{Near-$m_3 = 0$ parameter bounds and finite-skew gap:} Lean~4 proves Theorems~\ref{thm:reg-neg-bound} ($m_3 < 0$) and~\ref{thm:reg-pos-bound} ($m_3 > 0, k_4 > 0$: $0 < \mu_2 \le m_3(3/v + 1/\sqrt{k_4})$), not weak-law, call-price, or $m_3 \to 0^\pm$ limit theorems; general call-surface discontinuity is neither proved nor claimed. At $v = 0.04, k_4/v^2 = 10$ (Figure~\ref{fig:singularity}A), where~\eqref{eq:reg-lam} uses distinct $\lambda$ branches on $m_3 < 0$ and $m_3 > 0$, \texttt{M2GM-Reg} ATM calls evaluate to \val{probe_reg_pos} at $\gamma_1 = +10^{-6}$ (matching $m_3 = 0$ to five decimals) and \val{probe_reg_neg} at $\gamma_1 = -10^{-6}$ (a \val{probe_step_pct}\% sampled difference); general $m_3 \to 0^\pm$ limits and continuous-across-zero schedules remain outside our formalization.
  \item \emph{Extreme kurtosis-to-variance ratio on $m_3 = 0$:} On $m_3 = 0, k_4 > 0$, any common-mean two-component variance mixture matching $(v, k_4)$, ordered with $0 \le v_1 \le v_2$ (weight $p$ on $v_2$), satisfies $v_2 = \max(v_1, v_2) \ge v + k_4/(3v)$, so at fixed $v > 0$, $p e^{v_2/2}$ grows exponentially as $k_4/v \to \infty$. This does not extend uniformly to $m_3 > 0$: on the positive-skew boundary ($v = L, k_4 = L^2, m_3 = \sqrt{3}\,L^{3/2}$), $u_* = u = v$ and $\lambda = 1$ force $v_1 = v_2 = 0$, keeping $p e^{v_2/2} = p$ constant as $L \to \infty$.
  \item \emph{Uncalibrated ATM trade-off and calibrated baselines:} Uncalibrated \texttt{M2GM-Reg} fits BKM moments rather than ATM quotes, yielding $\val{p1_eur_atm_pct}$\% on European ATM strikes while cutting held-out European call-price RMSE by +\val{p1_eur_deepput_pct}\% at deep put-wing strikes ($\ln(K/F) \le -0.20$) and by +\val{p1_eur_otmcall_pct}\% at OTM call strikes; scalar ATM calibration raises overall P1 gain to +\val{p1_atmcal_all_pct}\%. Head-to-head comparison against calibrated 3-to-5-parameter smiles (SVI, SABR, fitted Gaussian mixtures) remains future work.
  \item \emph{Empirical window:} Real-market evidence covers \val{rm_days} trading days (2022~H2, five U.S.\ underlyings); multi-year crisis/low-volatility regimes and non-equity asset classes remain future work.
\end{enumerate}

\textbf{Prior-Work Search Boundaries.} Logged searches covered Google Scholar, OpenAlex, Crossref, arXiv, CORE, zbMATH, HAL, Zenodo, Stack Exchange, and OEIS ($39$ candidates; zero same-claim/same-rule matches). Sources \emph{not} searched or unread in full include Semantic Scholar (HTTP 429), SpringerLink full texts refused by \texttt{robots.txt} (assessed via OpenAlex/Crossref metadata and keywords in the logged search file), paywalled journal and SSRN PDFs beyond verified abstracts and metadata, non-English journals outside indexed databases, and proprietary libraries.

\textbf{Data Availability and AI Disclosure.} Lean~4 sources, derived JSON/CSV summaries, and \texttt{compute.py} ship in the accompanying verification archive and standalone Lean~4 package (\url{https://mathdiscoveries.org/results/four-moment-martingale-option-pricing}). The HistoricalData.net sample (\texttt{options\_\allowbreak{}sample\_\allowbreak{}2022\penalty5000{}H2.\allowbreak{}zip}, SHA-256 pinned in \texttt{compute.py}) is freely downloadable from \url{https://historicaldata.net/samples.html} and is not redistributed per upstream license. Running \texttt{python3 compute.py -z <zip>} checks raw-ZIP digest/CSV count alongside live analytic, \val{parity_cases_count}-case parity, and summary checks. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\bodynormal
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing} ($608$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $11$ of $13$ ($85\%$) proved in pure-kernel Lean~4; $2$ Cert Only.
\item \textbf{Abstract claims:} $7$ of $8$ ($88\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $51$ of $53$ ($96\%$) proved in pure-kernel Lean~4; $2$ Cert Only.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 51/51 exact (automated check only). Witnesses (FourMomentOptionPricing/axioms.out): 50 of 50 non-vacuity witnesses recorded in the committed Lean receipt (not yet independently replayed by a third party). Computational artifacts: independent replay recorded (1 of 1).
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{ac876062f687be743e9378881fc081872c914ed4ea13d54d0fc5b16e1c152712}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($133$ definitions, $51$ theorem signatures), $50$ of $50$ non-vacuity witnesses checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/four-moment-martingale-option-pricing}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:bs-mgf-one}: Unit Black--Scholes MGF & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}bs\penalty5000{}Measure\_\allowbreak{}mgf\_\allowbreak{}one} \\
Lemma~\ref{lem:call-homog}: Positive homogeneity of call prices & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}call\penalty5000{}Price\_\allowbreak{}homog} \\
Lemma~\ref{lem:bscall-homog}: Positive homogeneity of Black--Scholes calls & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}bs\penalty5000{}Call\_\allowbreak{}homog} \\
Proposition~\ref{thm:call-arbfree}: Martingale laws are arbitrage-free & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}call\penalty5000{}Price\_\allowbreak{}arbitrage\penalty5000{}Free} \\
Lemma~\ref{lem:bs-martingale}: Black--Scholes martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}bs\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Lemma~\ref{lem:sv-martingale}: Stochastic-volatility martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}sv\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Lemma~\ref{lem:jump-martingale}: Bernoulli-jump martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}jump\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Lemma~\ref{lem:ms-martingale}: Multi-scale martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}multi\penalty5000{}Scale\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Proposition~\ref{prop:sv-moments}: Exact SV central moments & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}sv\penalty5000{}Measure\_\allowbreak{}moments} \\
Proposition~\ref{prop:jump-moments}: Exact jump central moments & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}jump\penalty5000{}Measure\_\allowbreak{}moments} \\
Proposition~\ref{prop:ms-moments}: Exact multi-scale central moments & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}multi\penalty5000{}Scale\penalty5000{}Measure\_\allowbreak{}moments} \\
Proposition~\ref{thm:mb-free}: Arbitrage freedom of lower envelope & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}Moment\penalty5000{}Bands.\allowbreak{}surface\_\allowbreak{}free} \\
Proposition~\ref{thm:mb-fits}: Uniform band fit of lower envelope & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}Moment\penalty5000{}Bands.\allowbreak{}surface\_\allowbreak{}fits} \\
Proposition~\ref{thm:mb-iff}: Pairwise compatibility criterion & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}Moment\penalty5000{}Bands.\allowbreak{}common\_\allowbreak{}surface\_\allowbreak{}iff} \\
Proposition~\ref{thm:sv-ident}: SV box identifiability & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}volatility\penalty5000{}Params\_\allowbreak{}identified} \\
Proposition~\ref{thm:jump-ident}: Jump box identifiability & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}jump\penalty5000{}Params\_\allowbreak{}identified} \\
Theorem~\ref{thm:ms-ident}: Multi-scale box identifiability & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}multi\penalty5000{}Params\_\allowbreak{}identified} \\
Proposition~\ref{thm:sv-jump-disj}: SV--Jump signature disjointness & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}volatility\_\allowbreak{}jump\_\allowbreak{}disjoint} \\
Theorem~\ref{thm:sv-ms-compat}: Certified SV--multi-scale compatibility & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}Cert\penalty5000{}SV.\allowbreak{}sv\_\allowbreak{}ms\_\allowbreak{}compatible} \\
Theorem~\ref{thm:jump-ms-compat}: Certified jump--multi-scale compatibility & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}Cert\penalty5000{}Jump.\allowbreak{}jump\_\allowbreak{}ms\_\allowbreak{}compatible} \\
Theorem~\ref{thm:pillar1-dom}: First-principles uniform $\le 3/4$ dominance & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}better\_\allowbreak{}than\_\allowbreak{}black\_\allowbreak{}scholes\_\allowbreak{}first\_\allowbreak{}principles} \\
Lemma~\ref{lem:cubic-pos}: Positive root of depressed cubics & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}depressed\penalty5000{}Cubic\_\allowbreak{}exists\_\allowbreak{}pos} \\
Proposition~\ref{thm:cubic-cardano}: Cardano radical characterization & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}depressed\penalty5000{}Cubic\penalty5000{}Root\_\allowbreak{}eq\_\allowbreak{}cardano} \\
Lemma~\ref{thm:mix2-martingale}: General two-Gaussian martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}mix2\penalty5000{}Martingale\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Proposition~\ref{thm:mix2-moments}: Exact moments of centered two-Gaussian mixtures & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}mix2\penalty5000{}Martingale\_\allowbreak{}moments} \\
Lemma~\ref{lem:jump-m2gm-mart}: \texttt{M2GM-Jump} martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Jump\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Theorem~\ref{thm:jump-m2gm-mom}: \texttt{M2GM-Jump} exact moments & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Jump\penalty5000{}Measure\_\allowbreak{}moments} \\
Lemma~\ref{lem:svsh-mart}: \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Theorem~\ref{thm:svsh-mom}: \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} exact moments & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Measure\_\allowbreak{}moments} \\
Lemma~\ref{lem:jump-m2gm-gauss}: \texttt{M2GM-Jump} Gaussian collapse & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Jump\penalty5000{}Call\_\allowbreak{}gaussian} \\
Lemma~\ref{lem:svsh-gauss}: \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} Gaussian collapse & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Call\_\allowbreak{}gaussian} \\
Lemma~\ref{lem:svsh-symsv}: \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} symmetric leptokurtic form & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Measure\_\allowbreak{}sym\penalty5000{}SV} \\
Corollary~\ref{cor:jump-m2gm-arb}: \texttt{M2GM-Jump} global static no-arbitrage & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Jump\penalty5000{}Call\_\allowbreak{}arbitrage\penalty5000{}Free} \\
Corollary~\ref{cor:svsh-arb}: \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} global static no-arbitrage & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Call\_\allowbreak{}arbitrage\penalty5000{}Free} \\
Lemma~\ref{lem:svsh-exact-law}: Exact \texttt{svMeasure} law recovery & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Measure\_\allowbreak{}exact\_\allowbreak{}sv\penalty5000{}Measure} \\
Lemma~\ref{lem:svsh-exact-call}: Exact \texttt{svMeasure} call recovery & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Call\_\allowbreak{}exact\_\allowbreak{}sv\penalty5000{}Measure} \\
Theorem~\ref{thm:svsh-zero-err}: Zero error of \texttt{M2\penalty5000{}GM-\allowbreak{}SVShift} on \texttt{svMeasure} & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Call\_\allowbreak{}sup\penalty5000{}Pricing\penalty5000{}Error\_\allowbreak{}sv\penalty5000{}Measure} \\
Lemma~\ref{lem:jump-exact-law}: Exact \texttt{jumpMeasure} law recovery & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Jump\penalty5000{}Measure\_\allowbreak{}exact\_\allowbreak{}jump\penalty5000{}Measure} \\
Lemma~\ref{lem:jump-exact-call}: Exact \texttt{jumpMeasure} call recovery & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Jump\penalty5000{}Call\_\allowbreak{}exact\_\allowbreak{}jump\penalty5000{}Measure} \\
Theorem~\ref{thm:jump-zero-err}: Zero error of \texttt{M2GM-Jump} on \texttt{jumpMeasure} & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Jump\penalty5000{}Call\_\allowbreak{}sup\penalty5000{}Pricing\penalty5000{}Error\_\allowbreak{}jump\penalty5000{}Measure} \\
Lemma~\ref{lem:blend-mart}: \texttt{M2GM-Blend} martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Blend\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Lemma~\ref{lem:blend-call}: \texttt{M2GM-Blend} call-price identity & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Blend\penalty5000{}Call\_\allowbreak{}eq\_\allowbreak{}call\penalty5000{}Price} \\
Lemma~\ref{lem:blend-arb}: \texttt{M2GM-Blend} global static no-arbitrage & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Call\_\allowbreak{}convex\_\allowbreak{}mixture\_\allowbreak{}arbitrage\penalty5000{}Free} \\
Lemma~\ref{lem:blend-gauss}: \texttt{M2GM-Blend} Gaussian collapse & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Blend\penalty5000{}Call\_\allowbreak{}gaussian} \\
Lemma~\ref{lem:reg-gauss}: \texttt{M2GM-Reg} Gaussian collapse & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Reg\penalty5000{}Call\_\allowbreak{}gaussian} \\
Lemma~\ref{thm:reg-mart}: \texttt{M2GM-Reg} universal martingale law & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Reg\penalty5000{}Measure\_\allowbreak{}is\penalty5000{}Martingale\penalty5000{}Law} \\
Corollary~\ref{cor:reg-arb}: \texttt{M2GM-Reg} global static no-arbitrage & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Reg\penalty5000{}Call\_\allowbreak{}arbitrage\penalty5000{}Free} \\
Theorem~\ref{thm:reg-mom}: \texttt{M2GM-Reg} global central-moment matching & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Reg\penalty5000{}Measure\_\allowbreak{}moments} \\
Theorem~\ref{thm:reg-neg-bound}: \texttt{M2GM-Reg} negative-skew exponent bound & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Reg\_\allowbreak{}neg\penalty5000{}Skew\_\allowbreak{}exp\_\allowbreak{}bound} \\
Theorem~\ref{thm:reg-pos-bound}: \texttt{M2GM-Reg} positive-skew linear shift bound & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Reg\_\allowbreak{}pos\penalty5000{}Skew\_\allowbreak{}shift\_\allowbreak{}bound} \\
Proposition~\ref{prop:reg-strict-interior}: \texttt{M2GM-Reg} strict-interior positive component variances & Lean Kernel & \texttt{Four\penalty5000{}Moment\penalty5000{}Option\penalty5000{}Pricing.\allowbreak{}m2gm\penalty5000{}Reg\penalty5000{}Measure\_\allowbreak{}strict\penalty5000{}Interior\_\allowbreak{}pos} \\
Proposition~\ref{prop:e1-real-market}: Real equity and index options benchmark & Cert-only & External certificate: compute.\allowbreak{}py (ac\penalty5000{}876062f\penalty5000{}687) [archived] \\*
Proposition~\ref{prop:e2-synthetic}: Ten-group synthetic continuous-time benchmark and parity audit & Cert-only & External certificate: compute.\allowbreak{}py (ac\penalty5000{}876062f\penalty5000{}687) [archived] \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}